\documentclass[11pt]{amsart}

\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,mathtools,booktabs}
\usepackage[a4paper,top=28mm,bottom=28mm,left=28mm,right=28mm,headsep=8mm]{geometry}
\usepackage{xcolor,tikz,microtype,needspace}
\usetikzlibrary{arrows.meta}
\definecolor{sea}{RGB}{0,82,89}
\definecolor{rust}{RGB}{156,63,24}
\definecolor{slate}{RGB}{51,66,84}
\usepackage[colorlinks=true,linkcolor=sea,citecolor=sea,urlcolor=sea,bookmarksopen=true,bookmarksdepth=1]{hyperref}
\usepackage{orcidlink}
\hypersetup{pdfauthor={Mohan Kolli},pdftitle={Sharp asymptotics for the free-energy gap in the circular log gas},
pdfsubject={The first splitting threshold across inverse temperature one},
pdfkeywords={circular beta ensemble, entropy, stability, logarithmic interaction}}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\T}{\mathbb T}
\newcommand{\D}{\mathbb D}
\newcommand{\E}{\mathbb E}

\newcommand{\eps}{\varepsilon}
\newcommand{\es}{\varepsilon_*}
\newcommand{\KL}{\operatorname{KL}}
\newcommand{\Ent}{\operatorname{Ent}}
\newcommand{\Var}{\operatorname{Var}}
\newcommand{\one}{\mathbf 1}

\newcommand{\step}[1]{\par\smallskip\Needspace{3\baselineskip}\noindent\textbf{#1.}\enspace}
\newcommand{\sect}[1]{\S\ref{#1}}
\newcommand{\wint}{\mathcal W}
\newcommand{\ampl}{\mathcal A}
\newcommand{\pred}{\mathcal R}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\numberwithin{equation}{section}
\allowdisplaybreaks[1]
\title[The free-energy gap in the circular log gas]{Sharp asymptotics for the free-energy gap in the circular log gas}
\date{}
\dedicatory{{\upshape{\large Mohan Kolli\,\orcidlink{0009-0008-0270-2045}}\\[3pt]
{\small\href{mailto:mohan@atemporalresearch.org}{\texttt{mohan@atemporalresearch.org}}}\\[5pt]
{\small\color{sea} 1 January 2027}}}
\begin{document}
\begin{abstract}
We determine how far the free-energy deficit of a centred circular
log gas can lie below its first splitting threshold when the joint
relative entropy is at least $t$. We take the supremum over labelled
laws, allowing both the intensity and the dependence between particles
to vary. For $N\ge2$ and fixed inverse temperature $0<\beta<2$, we
compute the leading coefficient of this gap as $t\to\infty$. The
scale is $e^{-\beta t/2}$ for $\beta<1$, $t e^{-t/2}$ for $\beta=1$
and $e^{-t/2}$ for $\beta>1$. A single asymptotic formula holds
uniformly for bounded $N$ and $\beta$ in compact subsets of $(0,2)$,
even when $\beta$ crosses one. Below one, the leading contribution
comes from configurations with zero or two particles on the side
normally occupied by a single particle. At one, a whole interval of
logarithmic scales contributes. Above one, the leading coefficient
depends on the optimal intensity between the two clusters.
\end{abstract}
\maketitle
\markboth{Mohan Kolli}{The free-energy gap in the circular log gas}

\section{The entropy constraint and the splitting threshold}\label{question}

A centred gas can have arbitrarily large joint relative entropy while its
free-energy deficit stays below the first splitting threshold. How close
to the threshold must it come?

Use angular measure $\dd z$ of mass $2\pi$ on $\T=\{z\in\mathbb C:|z|=1\}$.
Fix $N\ge2$, $m=N-1$ and $0<\gamma=\beta/2<1$. For $n$ labels let
$\ell(z,w)=-\log |z-w|$, $H_n=\sum_{i<j}\ell(z_i,z_j)$ and
\[
 Z_n=\frac{\Gamma(1+n\gamma)}{\Gamma(1+\gamma)^n},
 \qquad L_n=\frac{e^{-2\gamma H_n}}{(2\pi)^n Z_n}.
\]
This is the circular ensemble by Dyson's integral \cite[(1.4)]{M}.
We use $Z_0=1$, empty products equal to one and $\binom N0=1$.
Both $L_0$ and its images $L_{0,c}$ are the point mass on the empty
configuration. For $n\ge1$
a law is a probability density $P$ on $\T^n$ with respect to product
angular measure, of finite entropy $\Ent(P)=\int P\log P$ and finite
mean interaction. The intensity $\rho$, the sum of its marginal densities, has mass $n$
and must have finite entropy. We do not require permutation symmetry.
Centring means $\int z\rho(z)\dd z=0$.

For equal masses write $\KL(f\Vert g)=\int f\log(f/g)$, with integrand
zero for $f=0$ and $+\infty$ for $f>0=g$. Set $0\log0=0$ and use natural
logarithms. Write $U^f(z)=\int\ell(z,w)f(w)\dd w$ and $D(f)=\int f U^f$,
with no factor $1/2$. Our two entropies and deficit are
\begin{equation}\label{free}
 \begin{aligned}
 K&=\KL(P\Vert L_n),\qquad M=\KL(\rho\Vert n/(2\pi)),\\
 F&=K-(1-\gamma)M-\gamma D(\rho)\ge0 .
 \end{aligned}
\end{equation}
The inequality is the sharp free-energy bound \cite[Theorem 3]{M}.
For $n=N$, the first splitting threshold and the optimal gap are
\begin{equation}\label{target}
 \begin{aligned}
 \es&=\log\frac{Z_N}{N Z_m}+(1-\gamma)(N\log N-m\log m),\\
 R_{N,\beta}(t)&=\sup\{\es-F(P): P\ \text{centred},\ K(P)\ge t,\ F(P)<\es\}.
 \end{aligned}
\end{equation}
We do not assume attainment. On centred laws $K$ is bounded when
$F\le\eps<\es$ for fixed $\eps$, yet unbounded on $F<\es$
\cite[Theorem S9]{S}.
The earlier estimate $\es-F\le C_{N,\beta}K^{-1/4}$ for $K>0$
and examples with $\es-F\asymp e^{-K/2}$ left the rate open
\cite[\S S5.6, Remark~(1)]{S}. We answer the rate question in
\cite[\S10]{M} and \cite[\S S8, Question~2]{S} without using Theorem~S9.
An explicit stability constant on every sublevel remains open here.

\newpage
\section{Main result and the transition at inverse temperature one}\label{law}

Define the entropy offset $\kappa=\kappa_{N,\beta}$ and the predicted width by
\begin{equation}\label{offset}
 \begin{aligned}
 \kappa&=\log\frac{Z_N}{N Z_m}
  -(1+m\gamma)\big[(m-1)\log(m-1)+N\log N-2m\log m\big],\\
 D_t&=\exp((\kappa-t)/2).
 \end{aligned}
\end{equation}
Use $D_t$ below only for $t>\kappa$. For a width $0<d<1$, the integral that distinguishes the three regimes is
\begin{equation}\label{window}
 \wint_\beta(d)=d\int_d^1 w^{\beta-2}\dd w
  =\begin{cases}
     (d-d^\beta)/(\beta-1),&\beta\ne1,\\
     d\log(1/d),&\beta=1 .
    \end{cases}
\end{equation}
Below one put
\begin{equation}\label{belowcoeff}
 C_0=\frac{m^{1-\gamma}}{N}
 \frac{\Gamma(1+N\gamma)\Gamma(1-2\gamma)}
 {\Gamma(1+\gamma)\Gamma(1-\gamma)\Gamma(1+(m-1)\gamma)},
 \qquad C_2=\frac{m^\gamma}{2\cos(\pi\gamma)} .
\end{equation}
Above one put $C_+=2(1-\gamma)\sqrt m\,\mathrm B(1-1/\beta,1-1/\beta)/\pi$,
where $\mathrm B$ is Euler's beta function. Use each expression only
on its indicated side. The factor
\begin{equation}\label{ampl}
 \ampl_{N,\beta}=
 \begin{cases}
 (1-\beta)(C_0+C_2),&0<\beta<1,\\
 2\sqrt m/\pi,&\beta=1,\\
 (\beta-1)C_+,&1<\beta<2
 \end{cases}
\end{equation}
is positive and continuous, including at one (see \sect{transfer}).

\begin{theorem}\label{main}\normalfont
Fix a count ceiling $N_0\ge2$ and a compact set $J\subset(0,2)$.
For all sufficiently large $t$, simultaneously for $2\le N\le N_0$
and $\beta\in J$, we have $t>\kappa_{N,\beta}$ and the set in
\eqref{target} is nonempty and bounded. Uniformly over these parameters,
\begin{equation}\label{answer}
 \boxed{\displaystyle R_{N,\beta}(t)\sim
    \pred_{N,\beta}(t):=\ampl_{N,\beta}\,\wint_\beta(D_t)}
    \qquad (t\to\infty).
\end{equation}
That is, for any prescribed relative error, a single starting time works
for the whole range. At fixed $N$ and $\beta$, the three leading terms are
\begin{equation}\label{fixed}
 \begin{cases}
  (C_0+C_2)e^{\beta\kappa/2}e^{-\beta t/2},&\beta<1,\\
  (\sqrt m/\pi)e^{\kappa/2}\,t e^{-t/2},&\beta=1,\\
  C_+e^{\kappa/2}e^{-t/2},&\beta>1 .
 \end{cases}
\end{equation}
At fixed $N$ along \emph{every} pair of sequences $t\to\infty$,
$\beta\to1$ with $0<\beta<2$,
$R_{N,\beta}(t)\sim(2\sqrt m/\pi)\wint_\beta(D_t)$.
The offset in $D_t$ always uses the current $\beta$.
\end{theorem}

\step{Two particles}
For $N=2$, the identity $\Gamma(1+x)\Gamma(1-x)=\pi x/\sin(\pi x)$
gives $C_0=C_2=1/(2\cos(\pi\gamma))$ below one.
At $\beta=1$, $Z_2=4/\pi$, $\es=\log(4/\pi)$ and
$\kappa=-\log(4\pi)$. In particular
\[
 \ampl_{2,1}\wint_1(D_t)=\frac{2}{\pi}D_t\log(1/D_t)
 =\frac{e^{\kappa/2}}{\pi}(t-\kappa)e^{-t/2}.
\]
The factor $1/2$ in $\log(1/D_t)=(t-\kappa)/2$ cancels the $2$ in
$2/\pi$. Since $e^{\kappa/2}=1/(2\sqrt\pi)$, the coefficient of
$t e^{-t/2}$ is $1/(2\pi^{3/2})$.
Replacing $t$ by $1+t$ in the prefactor leaves this coefficient unchanged.

\step{Seeing the window}
For $t>\kappa$ write $L=\log(1/D_t)$ and $\lambda=(\beta-1)L$. Then
\begin{equation}\label{average}
 \frac{\wint_\beta(D_t)}{D_t L}=\int_0^1 e^{-\lambda u}\dd u
 =\begin{cases}(1-e^{-\lambda})/\lambda,&\lambda\ne0,\\1,&\lambda=0.\end{cases}
\end{equation}
For instance, if $\beta=1+2/t$, the factor on the left tends to $1-e^{-1}$.
Dropping $D_t^\beta$ from the difference of powers would replace this
limit by one. No bound on $|\beta-1|t$ is imposed. The paired powers
interpolate the leading term and give no second-order assertion.

\Needspace{8\baselineskip}
\section{Mechanism and relation to earlier work}\label{story}

\step{A particle on the wrong side}
At high centred entropy below the threshold, a change of disk coordinates
puts one particle near $+1$ and the other $m$ near $-1$ with high probability.
In this balanced frame the reference Poisson profiles at $\pm r$
have width parameter $d=1-r$. Now ask how much can be gained by letting a
particle leave its group. At angular distance $w$ from the opposite
pole, for $d\ll w\ll1$, its assigned Poisson profile is of order
$d$ and the opposite profile of order $d/w^2$. These are the reference
profiles in \sect{weight}. The actual law need not have those pointwise
tails. The powers in the variational calculation give
\[
 d^\gamma(d/w^2)^{1-\gamma}\dd w=d\,w^{\beta-2}\dd w .
\]
For $\beta\to\beta_0<1$ the lower end matters, down to distances of order $d$.
One needs the exact integrals with zero or two particles on the
singleton side. For $\beta\to\beta_0>1$ the leading gain comes instead from
points away from both poles, where the competing law can change the
intensity. At $\beta=1$ every intermediate interval of fixed logarithmic
length contributes on the same scale. Equation \eqref{average} describes
how this balance changes as $\beta$ varies with $t$.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=Stealth,
 stage/.style={align=center,font=\small,rounded corners=2pt,draw=sea!55,
 fill=sea!4,inner xsep=5pt,inner ysep=4pt,minimum height=1.03cm},
 regime/.style={stage,draw=rust!55,fill=rust!4,text width=3.6cm},
 line/.style={draw=slate,line width=.55pt,-{Stealth[length=1.85mm]}}]
 \node[stage,text width=5.65cm] (a) at (-3.42,0)
   {Arbitrary competitor\\localize and charge the exceptions};
 \node[stage,text width=5.65cm] (b) at (3.42,0)
   {Trial law\\retain enough mass and centre};
 \node[stage,text width=7.2cm] (c) at (0,-1.65)
   {Compare at width $d$\\recover the offset $\kappa$ in the centred frame};
 \node[regime] (l) at (-4.57,-3.32) {$\beta\to\beta_0<1$\\two count integrals};
 \node[regime] (m) at (0,-3.32) {$\beta\to1$\\intermediate distances};
 \node[regime] (r) at (4.57,-3.32) {$\beta\to\beta_0>1$\\optimize the intensity};
 \node[stage,text width=8.1cm] (e) at (0,-5)
   {Transfer both bounds to $K\ge t$\\use compactness for a common onset};
 \draw[line] (a.south) -- ([xshift=-2.5cm]c.north);
 \draw[line] (b.south) -- ([xshift=2.5cm]c.north);
 \draw[line] ([xshift=-2.7cm]c.south) -- (l.north);
 \draw[line] (c.south) -- (m.north);
 \draw[line] ([xshift=2.7cm]c.south) -- (r.north);
 \draw[line] (l.south) -- ([xshift=-2.7cm]e.north);
 \draw[line] (m.south) -- (e.north);
 \draw[line] (r.south) -- ([xshift=2.7cm]e.north);
\end{tikzpicture}
\caption{Proof of Theorem~\ref{main}. Each middle case requires an
upper estimate and a matching trial. The limiting inverse temperature
$\beta_0$ is interior. The trials use the preliminary upper estimate
\eqref{approach}.}\label{diagram}
\end{figure}

\step{What an ensemble average leaves open}
Forrester and Keating \cite[Corollary 1]{FK} find a logarithmic
case for a prescribed negative power $2\mu$ of a characteristic
polynomial approaching the circle. With $2\mu=-\beta$ the first
transition occurs at $\beta=1$. Above it their power of distance to
the boundary is $1-\beta$. Taking that distance comparable to $d$
and multiplying the prescribed moment by $d^\beta$ already predicts
the change of scales. For a different large parameter,
Chhaibi, M\'eliot, Najnudel and Nikeghbali \cite[Theorem B]{CMNN}
obtain a logarithmic enhancement for a critical positive moment
as the size of a circular ensemble grows.

Here the ensemble size can stay at two. The field in the exceptional
integral depends on the very law being optimized. In particular,
maximizing only the mass of configurations between the groups
would miss two leading costs. One is paid by the typical law for
excluding those points. The other is an entropy cost for the intensity
they carry. Their coefficients are $\gamma$ and $1-\gamma$, respectively.
They explain the beta function in $C_+$.

In the transport problem of Carvalho Corso \cite[Theorem 2.2]{CC}
the one-particle density is prescribed. Carlen's stability estimate
for the logarithmic Hardy--Littlewood--Sobolev inequality
\cite[Theorem 1.3 and \S7]{Carlen} controls a one-body density.
Here both the dependence between labels and the intensity vary.
A common disk map preserves the deficit, but we must impose the
joint entropy constraint in the centred frame.

\section{From width to entropy}\label{transfer}

We first reduce the result to two width estimates. The appendices
supply stability and localization. We work along sequences with fixed
$N$ and an interior limit of $\beta$. Constants may depend on $N$
and a compact interior interval for $\beta$. In each regime of
Figure~\ref{diagram} the required estimates have the following form. Write $\Phi(d)=\ampl_{N,\beta}\wint_\beta(d)$ and
$g=\es-F$.
\begin{enumerate}
\item Given any sequence of centred laws with $K\to\infty$ and $g>0$,
there is a subsequence with fitted widths $d\to0$ such that
\begin{equation}\label{up}
 K\le 2\log(1/d)+\kappa+o(1),\qquad g\le(1+o(1))\Phi(d).
\end{equation}
\item Given $\eta\in(0,1)$ and widths $d\to0$, eventually there are
centred trials with
\begin{equation}\label{lo}
 K\ge 2\log(1/d)+\kappa-\eta,\qquad g\ge(1-\eta)\Phi(d).
\end{equation}
\end{enumerate}
These statements are along sequences with fixed count and an interior limit of the inverse temperature.
For \eqref{lo} above one the aperture may depend on $\eta$ and the
limiting parameter. It is fixed before taking the width limit.

\step{A positive continuous coefficient}
As $\beta\uparrow1$, both $(1-\beta)C_0$ and $(1-\beta)C_2$
tend to $\sqrt m/\pi$. For the first use
$(1-2\gamma)\Gamma(1-2\gamma)\to1$,
$\Gamma(1+N/2)/\Gamma(1+(m-1)/2)=N/2$ and
$\Gamma(3/2)\Gamma(1/2)=\pi/2$. For the second use
$\cos(\pi\gamma)\sim\pi(1-\beta)/2$.
For $\beta\downarrow1$ set $z=1-1/\beta$.
Since $\mathrm B(z,z)\sim2/z$, $(\beta-1)C_+\to2\sqrt m/\pi$.
This proves the continuity asserted in \eqref{ampl}.
Thus at a limiting inverse temperature below one it suffices to recover
$(C_0+C_2)d^\beta$, and above one it suffices to recover $C_+d$.
At a limit of one we need $(2\sqrt m/\pi)\wint_\beta(d)$.

\step{Uniform control of a shift}
For $L=\log(1/d)>0$, the logarithmic derivative of $\wint_\beta(d)$
with respect to $d$ is
\[
 \frac{d\,\wint_\beta'(d)}{\wint_\beta(d)}
 =1-\frac{d^{\beta-1}}{\int_d^1 w^{\beta-2}\dd w}.
\]
The subtracted term is at most $(1-\beta)_++1/L$.
For $\beta\ge1$ compare the integral with $L d^{\beta-1}$.
For $\beta<1$ use $x/(1-e^{-x})\le1+x$ at $x=(1-\beta)L$.
Thus the derivative lies between zero and one for all sufficiently
small widths, uniformly on compact interior intervals. In particular
for $0<d_1\le d_2$ small enough,
\begin{equation}\label{shift}
 \Phi(d_1)\le\Phi(d_2)\le(d_2/d_1)\Phi(d_1).
\end{equation}

\step{Taking the supremum}
Any sequence of candidate violations of Theorem~\ref{main} has
a subsequence with constant $N$ and convergent $\beta$. The offset is
bounded there, so $D_t\to0$. For the lower estimate take
$d=e^{-\eta/2}D_t$. Then \eqref{lo} gives an actual law with $K\ge t$
and $g\ge(1-\eta)e^{-\eta/2}\Phi(D_t)$ by \eqref{shift}.
This also proves eventual nonemptiness. The gaps are bounded by $\es$.
If the upper estimate failed, for some fixed $\xi>0$ we could therefore
choose actual laws with $K\ge t$ and $g>(1+\xi)\Phi(D_t)$.
On the subsequence in \eqref{up}, $d\le e^{o(1)}D_t$.
Equation \eqref{shift} contradicts this excess. Letting $\eta\downarrow0$
proves the uniform assertion. At fixed parameters \eqref{fixed} follows
from \eqref{window} and \eqref{offset}. For moving parameters tending
to one, continuity of \eqref{ampl} alone suffices.

It remains to prove \eqref{up} and \eqref{lo}. To do so we must determine
the width in the competing law and the price of changing its intensity.

\Needspace{7\baselineskip}
\section{The cost of a split}\label{identities}

\step{Energy and frames}
For $n$ particles write $c_n=\gamma n\log(2\pi)+\log Z_n+(1-\gamma)n\log n$.
Expanding \eqref{free} gives
\begin{equation}\label{expand}
 F(P)=2\gamma\E_P H_n+\Ent(P)-\gamma D(\rho)
           -(1-\gamma)\Ent(\rho)+c_n .
\end{equation}
All kernel pairings used here are absolutely integrable against
the corresponding intensities. Indeed, finite entropy of $f$ gives
a uniform bound on $\int|\ell(x,y)| f(y)\dd y$ by testing entropy
against $\alpha|\ell(x,\cdot)|$, $0<\alpha<1$. For the joint pair
sum the kernel is bounded below and the mean is finite by hypothesis.
The Fourier formula \cite[Lemma 2.1]{M} gives, also for differences
of finite-entropy densities,
\[
 D(f)=\sum_{k\ge1}\frac{1}{k}\left|\int z^k f(z)\dd z\right|^2 .
\]
For example expand $-\log|1-rz\bar w|$ first with $r<1$.
For $r\ge1/2$ the absolute value of this kernel is bounded by a
constant plus $\log_+(1/|z-w|)$, so dominated convergence and the
nonnegative series give the formula.

On the disk we use the metric of curvature $-1$ with line element
$2|\dd a|/(1-|a|^2)$.
For $|a|<1$ put $p_a(z)=(1-|a|^2)/(2\pi|z-a|^2)$ and let
$L_{j,a}$ be the image of $L_j$ by a common disk automorphism
taking zero to $a$. Rotational invariance makes the choice immaterial.
For $j\ge1$ its intensity is $jp_a$ and each marginal is $p_a$.
The Poisson formula gives
\begin{equation}\label{potential}
 U^{p_a}(z)=-\log|z-a|,\qquad
 \int p_b U^{p_a}=-\log|1-\bar a b|.
\end{equation}
If $J_\phi>0$ is the angular derivative of a disk automorphism $\phi$,
\begin{equation}\label{chord}
 |\phi(x)-\phi(y)|^2=J_\phi(x)J_\phi(y)|x-y|^2 .
\end{equation}
Thus $D$ is invariant on signed differences of equal masses.
In \eqref{expand} the changes in the first two terms are
$-\gamma(n-1)\int\rho\log J_\phi$ and $-\int\rho\log J_\phi$.
The next two changes sum to $(\gamma n+1-\gamma)\int\rho\log J_\phi$.
So $F$ is invariant. The bounded log Jacobian at any fixed map
preserves finiteness. We keep track of the frame when computing $K$.

For $n\ge1$, centring is always possible. The continuous map
$a\mapsto n^{-1}\int (z-a)(1-\bar a z)^{-1}\rho(z)\dd z$
extends to the closed disk with boundary values $-a$, by dominated
convergence since the intensity has no atoms. It has an interior zero
by degree. This argument also applies to any individual group.

\step{Comparison with an unnormalized weight}
Given $\sigma=p_a+mp_b$ and a nonnegative density $s$ of mass $N$,
write $\Delta(z)=\prod_{i<j}(z_i-z_j)$ and set
\[
 J[\sigma;s](z)=e^{-c_N-\gamma D(\sigma)}|\Delta(z)|^{2\gamma}
          \prod_{i=1}^N\left(e^{2\gamma U^\sigma(z_i)}s(z_i)^{1-\gamma}\right).
\]
If $T$ has intensity $v$ and $\KL(v\Vert s)<\infty$, expansion gives
\begin{equation}\label{gibbs}
 \int T\log(T/J[\sigma;s])
   = F(T)+\gamma D(v-\sigma)+(1-\gamma)\KL(v\Vert s).
\end{equation}
Indeed the terms involving $U^\sigma$ integrate to
$-2\gamma\int v U^\sigma$. The square in the energy therefore uses
the full double integral. To justify the logarithms, note first that
$\log|\Delta|^{2\gamma}=-2\gamma H_N$ is integrable under $T$ by the
lower bound on $H_N$ and the finite mean interaction. The potential
of $\sigma$ is bounded at fixed centres. In our applications $\log s$
is bounded at fixed width or $v\le s/p$ for some $p>0$. In the latter
case $s(z_i)>0$ for every coordinate $T$-almost surely, and
$-s/e\le v\log(v/s)\le v\log(1/p)$. Together with finite entropy of
$v$ this gives $\int_{\{v>0\}}v|\log s|<\infty$. The weight itself is integrable
since the Vandermonde is bounded above and $s^{1-\gamma}$ is integrable.
For $T$ supported on $E$ the left side is at least $-\log\int_E J[\sigma;s]$
by normalizing the restricted weight.

\step{Conditioning}
Suppose $P=(1-p)Q+pT$ on disjoint events, with intensities
$\rho,u,v$ respectively. For $0<p<1$, writing
$h(p)=-p\log p-(1-p)\log(1-p)$, we have
\begin{align}
 F(P)&=(1-p)F(Q)+pF(T)-h(p)+\gamma p(1-p)D(v-u)\notag\\
 &\quad +(1-\gamma)\big[(1-p)\KL(u\Vert\rho)+p\KL(v\Vert\rho)\big].
 \label{mix}
\end{align}
The entropy of the joint law contributes $-h(p)$ by disjointness.
The marginal entropy difference gives the two relative entropies
even when supports overlap. Expanding the quadratic form gives the
term in $D(v-u)$.
Conditioning on a positive-probability event preserves finiteness
by domination and the bounded negative parts of the entropy integrands
and the pair kernel. For an event of probability zero we omit its conditional law.
We will repeatedly use the elementary bound
\begin{equation}\label{crudeKL}
 M\le K+C .
\end{equation}
Indeed $L_n$ is bounded by a constant times uniform product measure.
Thus $K+C$ bounds the relative entropy against that product, which
bounds the sum of the marginal entropies relative to uniform by the
chain rule. Convexity applied to their mean gives \eqref{crudeKL}.

\step{Conditioning on the count}
For $1\le k<N$ put
$\eps_k=c_N-c_k-c_{N-k}-\log\binom Nk$. In particular
$\eps_1=\es$. The smallest costs are exactly those of $k=1$ or $m$
(Appendix~\ref{cutappendix}).
Take a symmetric law $Q$ with exactly $k$ points in a set $I$ almost
surely. Write $q=\binom Nk Q$ on $I^k\times (I^c)^{N-k}$ and
let $q',q''$ be its two group marginals. Let $C$ be the sum of the
cross interactions $\ell$ between groups. Then
\begin{equation}\label{split}
\begin{aligned}
 F(Q)={}&\eps_k+F(q')+F(q'')+\KL(q\Vert q'\otimes q'')\\
 &\quad+2\gamma\big(\E_q C-\E_{q'\otimes q''}C\big).
\end{aligned}
\end{equation}
Indeed, $\Ent(Q)=\Ent(q)-\log\binom Nk$ by disjointness of the
label assignments. Apply the entropy chain rule to $q$, with finite
terms by comparison to uniform product measure. The two group
intensities are the restrictions of the full intensity to the two
sides, so their entropies add. The cross term in the full squared
energy is twice the product-law mean of $C$. Inserting these
identities into \eqref{expand} proves \eqref{split}.

\section{Cluster width and the entropy cost of exceptional configurations}\label{budget}

Write $r=1-d$ and set
\begin{equation}\label{bscale}
 B=B(d)=d+\wint_\beta(d).
\end{equation}
On compact interior intervals $B=O(d^c)$ for some $c>0$. Indeed replace
$\beta$ in the integral by any $c$ smaller than both one and the
minimum of $\beta$ on the interval.
If the limiting $\beta$ is below one, $B\asymp d^\beta$.
If it is above one, $B\asymp d$. When $\beta\to1$,
\begin{equation}\label{endpoints}
 d+d^\beta=o(B).
\end{equation}
Indeed $\wint_\beta(d)/d=\int_d^1 w^{\beta-2}\dd w$. In the other
ratio, $w=d/s$ reverses the endpoints and gives
$\wint_\beta(d)/d^\beta=\int_d^1s^{-\beta}\dd s$.
Restrict both integrals to $[e^{-A},1]$ for fixed $A>0$ and small $d$.
Each restricted integral tends to $A$. Now let $A\to\infty$.

\step{Symmetry and the choice of frame}
Start with any sequence as in \eqref{up}. Average over permutations.
The intensity and mean interaction are unchanged. By the entropy of
mixing, $K$ and $F$ decrease by the same amount in $[0,\log N!]$.
Thus $K$ still diverges. The gap can only increase and bounds the loss in $K$
from above because the original gap is positive.
For now use $P$ for the symmetrized law, in whatever common frame
is specified.

We record precisely what the first localization gives. Its proof combines
\eqref{free} and the identities in \sect{identities} with the stability
and cut arguments of Appendices~\ref{stability} and~\ref{cutappendix}.

\begin{proposition}[Balanced groups]\label{loc}\normalfont
Fix $N\ge2$ and suppose $\beta$ tends to an interior limit.
Let $P$ range along a sequence of symmetric centred laws with
$F<\es$ and $K\to\infty$. On a subsequence, changes of frame
put the groups near $r,-r$
with $d=1-r\to0$. More precisely, there is a cut
$I=\{z:|z-1|<s_0\}$, $3/4\le s_0\le5/4$,
whose radius may vary with the law.
Write $E$ for the event that the count in $I$ differs from one,
$p=P(E)$, and $Q,T$ for the conditional laws on $E^c,E$ with
intensities $u,v$. Then $p=o(1)$ and
$\|\rho-p_r-mp_{-r}\|_1=o(1)$.
For the ordered group marginals $q_+,q_-$ of $Q$ and their
intensities $u_+,u_-$, there are fitted centres $a,b$ with
hyperbolic displacements $o(1)$ from $r,-r$ respectively, such that
\begin{equation}\label{fit}
 H=\KL(q_+\Vert L_{1,a})+\KL(q_-\Vert L_{m,b})=o(1),\qquad
 F(q_+)+F(q_-)\ge c H .
\end{equation}
For $B_0=\{z:1/2\le|z-1|\le3/2\}$ and $\rho(B_0)=\int_{B_0}\rho$,
\begin{align}
 F(Q)&\ge\es+F(q_+)+F(q_-)-C\big(D_0+\rho(B_0)^2\big),\label{maincut}\\
 D_0&=\int |x-1|^2u_+(x)\dd x+\int |y+1|^2u_-(y)\dd y.\notag
\end{align}
\end{proposition}

\step{What the fit gives}
Put $\sigma=p_a+mp_b$. Hyperbolic displacement $o(1)$ implies
$p_a/p_r,p_b/p_{-r}=1+o(1)$ uniformly. For instance send one
centre to zero and use the ratio bounds for the Poisson kernel
at the image of the other. Projection to a random coordinate gives
\begin{equation}\label{project}
 \KL(u_+\Vert p_a)+\KL(u_-\Vert mp_b)\le mH.
\end{equation}
\step{Recovering the cost of the good event}
The squared distances in $D_0$ are bounded by four and have mean
$O(d)$ under the fitted Poisson laws by comparison with $p_{\pm r}$.
For $0\le f\le4$ and fixed $s>0$ use
$e^{sf}\le1+(e^{4s}-1)f/4$. The entropy inequality on each
normalized group gives $D_0\le mH/s+C_s d$. Also
$\rho(B_0)\le C(D_0+p)$, since the distances to the respective
poles are bounded below on $B_0$. Its square is $o(H+d+p)$.
Choosing $s$ large and then $d$ small, \eqref{maincut} gives
\begin{equation}\label{mainlaw}
 F(Q)\ge\es+c_1' H-C(d+p)
\end{equation}
for some $c_1'>0$. Moreover $x\one_{x>e^2}\le x\log x-x+1$ for
$x\ge0$. Apply this to the two intensity ratios and include $pv$
in the remainder. With $\sigma=p_a+mp_b$ we obtain
\begin{equation}\label{trunc}
 \rho\le e^2\sigma+e_0,\qquad e_0\ge0,\qquad \int e_0\le C(H+p).
\end{equation}

\step{The signed potential remains small}
In \emph{any} common frame,
\begin{equation}\label{smallpot}
 \|U^{u-\sigma}\|_\infty=o(1).
\end{equation}
Send each fitted centre separately to zero. The entropy of the
corresponding normalized intensity against uniform is $o(1)$
by \eqref{project} and invariance of relative entropy.
Test with both signs of $s\ell(x,\cdot)$ for fixed small $s>0$.
The log moment against uniform is $O(s^2)$ independently of $x$
because the mean is zero and there is a positive exponential moment
of the absolute kernel. Truncating first and using integrability gives
a bound $o(1)/s+O(s)$. Let $s\downarrow0$. Under any further
common disk map the potential of each signed difference, composed
with the map, changes only by a constant by \eqref{chord}.
Its angular mean in every frame is zero by Fubini. Thus its oscillation
controls its absolute value even for maps going out to the boundary.
Restore the masses and add.

\step{The assignment bound}
The following estimate is where the scale $B$ first enters the proof.
\begin{lemma}\label{cap}
Let $0<d=1-r<1$. Suppose $a,b$ have hyperbolic distance at most
one from $r,-r$, respectively. Let $I=\{|z-1|<s_0\}$,
$3/4\le s_0\le5/4$, and $E$ the event that the particle count
in $I$ differs from one. If $0\le\rho\le e^2\sigma+e_0$,
$\int\rho=N$, $e_0\ge0$ and $\int e_0\le w$, then
\begin{equation}\label{capbound}
 \int_E J[\sigma;\rho]\le C\big(B(d)+d^\gamma w^{1-\gamma}\big).
\end{equation}
Here $C$ depends only on $N$.
\end{lemma}
\begin{proof}
If $r<3/4$, then $d>1/4$ and both centres stay in a fixed compact
subdisk. The potential and Vandermonde factors are uniformly bounded
there. H\"older gives $\int \rho^{1-\gamma}\le(2\pi)^\gamma N^{1-\gamma}$,
so \eqref{capbound} follows from $B(d)\ge d$. Take $r\ge3/4$.
First we show that
\[
 V=e^{-D(\sigma)}|\Delta|^2\prod_i e^{2U^\sigma(z_i)}
 \le C\sum_i p_a(z_i)\prod_{k\ne i} p_b(z_k).
\]
Both sides transform as joint densities. Indeed, if
$j=J_\phi$ and $A=\int\sigma\log j$, the energy changes by $-NA$, the potential
at each image point by $-(N\log j(z_i)+A)/2$, and
$|\Delta|^2$ gains $\prod_i j(z_i)^{N-1}$ by \eqref{chord}.
Send $b$ to zero and $a$ to $t$. The potential of $p_t$ is
$-\log|z-t|$ by the Poisson formula. Now
$V=(1-|t|^2)|\Delta|^2\prod_i|z_i-t|^{-2}$.
Sort the distances $l_i=|z_i-t|$ increasingly. For $i<k$ we have
$|z_i-z_k|\le2l_k$, leaving at most
$C(1-|t|^2)l_1^{-2}\prod_{k=2}^N l_k^{2(k-2)}$.
Since $l_k\le2$, the assignment of the nearest point to $t$ suffices.

Raise to the power $\gamma$ and use subadditivity. In each assignment
at least one coordinate is on its wrong side on $E$. Take a union
bound over that coordinate. Each unrestricted factor is at most
$N^{1-\gamma}$ by H\"older. Bounded displacement gives
$p_a\asymp p_r$ and $p_b\asymp p_{-r}$ by sending the reference
centre to zero. On the wrong side the assigned kernel is $O(d)$
and has mass $O(d)$. Thus the $e_0$ part costs
$O(d^\gamma w^{1-\gamma})$ by H\"older, and the part from the
assigned kernel itself costs $O(d)$. At angle $x$ from the other
pole the other kernel is at most $Cd/(d+x)^2$. Its contribution is
bounded by
\[
 C d\int_0^\pi (d+x)^{2\gamma-2}\dd x\le C' B(d).
\]
This proves the estimate with no pointwise control on $e_0$.
\end{proof}
\step{Recovering the price of a count error}
Assume $0<p\le1/2$. Equation \eqref{smallpot} implies
$D(v-u)\ge D(v-\sigma)-C$ by pairing $U^{u-\sigma}$ against
$2v-u-\sigma$. By \eqref{mix} and nonnegativity,
\[
 \gamma p(1-p)D(v-u)\le F(P)+h(p)\le\es+\log 2.
\]
In particular $p^2D(v-u)=O(p)$ even if $D(v-u)$ diverges. Hence
\[
 \gamma p(1-p)D(v-u)\ge \gamma pD(v-\sigma)-Cp .
\]
Take $s=\rho$ in \eqref{gibbs}. The term
$(1-\gamma)p\KL(v\Vert\rho)$ required by that identity is present
in \eqref{mix}. Write $Z_E=\int_E J[\sigma;\rho]$. This is positive
since $pv\le\rho$ puts all coordinates in $\{\rho>0\}$ almost surely
under $T$, and collisions have zero probability. Thus
\begin{align*}
 F(P)&\ge(1-p)F(Q)-p\log Z_E-h(p)-Cp\\
 &\ge\es+c_2' H-Cd+p\log(p/Z_E)-Cp,
\end{align*}
where $c_2'>0$ by \eqref{mainlaw} and
$h(p)\le p\log(1/p)+p$. The probability $p$ must remain visible.
Minimizing $p\log(p/Z_E)-(C+1)p$ gives $-e^C Z_E$, so
\[
 \es-F(P)+c_2'H+p
 \le Cd+e^C Z_E\le C'\big[B(d)+d^\gamma(H+p)^{1-\gamma}\big]
\]
by Lemma~\ref{cap} and \eqref{trunc}. Young's inequality bounds the
last mixed term with its coefficient by
$\eta(H+p)+C_\eta d$ for arbitrarily small fixed $\eta>0$.
Since $d\le B(d)$, this gives
\begin{equation}\label{absorb}
 0<\es-F(P),\qquad \es-F(P)+c_0(H+p)\le C B(d)
\end{equation}
with $c_0>0$. When $p=0$ use \eqref{mainlaw} directly.

It follows by \eqref{project}, \eqref{absorb} and Pinsker that
$\|\rho-\sigma\|_1=O(\sqrt B)$, since $\rho=(1-p)u+pv$.
The loss by symmetrization is now $O(B)$. In particular
\begin{equation}\label{approach}
 F=\es+o(1)
\end{equation}
along \emph{any} original subthreshold sequence with divergent centred
entropy. Otherwise apply the argument to a subsequence violating
\eqref{approach}.

\step{The sharp price of an exception}
By \eqref{mainlaw}, $F(Q)\ge\es-o(1)$. In \eqref{mix} all
corrections apart from $-h(p)$ are nonnegative. Thus
$pF(T)+pD(v-u)=o(1)$ when $p>0$.
Pair \eqref{smallpot} with $2v-u-\sigma$ to replace $D(v-u)$ by
$D(v-\sigma)$ up to $o(1)$. Also $p^2D(v-u)=o(B)$.
Use \eqref{gibbs} with $s=\rho$ in \eqref{mix}, this time keeping
the entropy of the retained intensity. With
$z=\int_E e^{\es}J[\sigma;\rho]$, the two remaining exceptional terms
satisfy $h(p)+p\log z\le\log(1+z)\le z$. We obtain
\begin{equation}\label{charge}
\begin{aligned}
 g\le{}&-(1-p)(F(Q)-\es)-(1-\gamma)(1-p)\KL(u\Vert\rho)\\
       &+\int_E e^{\es}J[\sigma;\rho]+o(B).
\end{aligned}
\end{equation}
When $p=0$ the inequality follows directly. This proof works also
if we shrink the good event while keeping $p=O(B)$,
$F(Q)\ge\es-o(1)$ and group divergences $o(1)$ against the same
references. We use this freedom above one.

\section{The entropy offset in the centred frame}\label{return}

\step{Geometry}
Write primes for the original centred frame. Set
\[
 X=1-|a'|^2,\quad Y=1-|b'|^2,\quad s=|1-\overline{a'}b'|,
 \qquad \tau=XY/s^2 .
\]
The quantity $\sqrt\tau$ is the hyperbolic secant of half the
distance between the centres in curvature $-1$. This follows by sending
$b'$ to zero. The two displacements in Proposition~\ref{loc} tend
to zero, so $\sqrt\tau=(1+o(1))(1-r^2)/(1+r^2)\sim d$.
Centring and $\|\rho'-\sigma'\|_1=o(1)$ imply $a'+mb'=o(1)$ by
the Poisson first moment. In particular $s\ge1-o(1)$ and $XY\to0$.
Since $|b'|\le 1/m+o(1)$, we have $|a'|\to1$ in all cases, and
\[
 s\to1+1/m,\qquad Y\to 1-1/m^2 .
\]
When $m=1$, both centres approach the boundary, without any required
comparison of $X$ and $Y$. Each is at least a constant times $d^2$.
Consequently
$\|\log\sigma'\|_\infty+\|U^{\sigma'}\|_\infty=O(1+|\log d|)$.

\step{Two profiles}
By \eqref{potential} and the Poisson entropy formula,
\begin{equation}\label{pair}
 \begin{aligned}
 D(\sigma')&=\log(1/\tau)-(m^2-1)\log Y-2N\log s,\\
 M(\sigma')&=\log(1/\tau)-(m-1)\log Y-2\log s
                 +m\log m-N\log N+o(1).
 \end{aligned}
\end{equation}
Indeed $\KL(p_c\Vert 1/(2\pi))=-\log(1-|c|^2)$ by
\eqref{potential}. For positive $f,g$ the excess of $\Ent(f+g)$
over $\Ent(f)+\Ent(g)$ lies between zero and $4\int\sqrt{fg}$,
by $\log(1+x)\le2\sqrt x$. This last integral is invariant under
common transport. In the balanced frame it tends to zero for
$p_a,mp_b$, by Cauchy--Schwarz on the two semicircles and concentration
at opposite poles. This proves the entropy formula. The energy
formula is exact. Both coefficients of $\log Y$ vanish for $m=1$.

\step{Returning an arbitrary competitor}
By \eqref{smallpot} paired with $u'+\sigma'$,
$D(u')=D(\sigma')+o(1)$. Expanding around $u'$,
\[
 D(\rho')=D(u')+2p\int U^{u'}(v'-u')+p^2D(v'-u').
\]
The middle term is $O(p(1+|\log d|))=o(1)$, and the last is
$o(B)$ by invariance on differences. By \eqref{project} and log sum
$\KL(u'\Vert\sigma')\le mH$. Since Pinsker gives
$\|u'-\sigma'\|_1=O(\sqrt B)$, the integral of $\log\sigma'$ against
$u'-\sigma'$ is $o(1)$. Hence $M(u')=M(\sigma')+o(1)$.

It is important that the exceptional law need not have bounded
entropy. Substitute $M(v')\le K(T')+C$ from \eqref{crudeKL} into
\eqref{free}. This gives $\gamma K(T')\le F(T')+\gamma D(v')+(1-\gamma)C$.
Using $F(T')=F(T)$, we obtain
\[
 pM(v')\le pK(T')+O(p)
 \le pF(T)/\gamma + 2pD(v-u)+2pD(u')+O(p)=o(1).
\]
Here $D(v')\le2D(v'-u')+2D(u')$ by positivity of the quadratic
form. The bound on $pF(T)+pD(v-u)$ was proved before \eqref{charge}.
Mixing changes the weighted marginal entropy by at most $Nh(p)$,
so $M(\rho')=M(\sigma')+o(1)$ as well. Symmetrization cost $o(1)$.
Substitute \eqref{approach} and \eqref{pair} into \eqref{free}.
The constant after subtracting $2\log(1/d)$ is
\[
 \log\frac{Z_N}{NZ_m}-
 (1+m\gamma)\big[(m-1)\log Y+2\log s\big]+o(1).
\]
For $m>1$ use $1-1/m^2=(m-1)N/m^2$ and $1+1/m=N/m$.
For $m=1$ discard the zero coefficient before taking the limit.
In both cases the result is
\begin{equation}\label{returnK}
 K=2\log(1/d)+\kappa+o(1).
\end{equation}

\step{A criterion for trials}
Use the exact balanced centres $a=r,b=-r$. Suppose that $s_1$ has
mass $N$ and is bounded above and away from zero for each fixed $d$.
This auxiliary density in \eqref{gibbs} need not be the intensity of the trial.
Take any subdensity of $e^{\es}J[\sigma;s_1]$ of mass $Z>1$ and
normalize it to obtain a law $P$. Assume in addition that its
intensity satisfies
\begin{equation}\label{trialclose}
 \|\rho-\sigma\|_1=O(B).
\end{equation}
The constant may depend on a fixed aperture. We verify \eqref{trialclose}
separately for each trial.
The law is bounded for fixed $d$ and has finite entropies and mean
interaction. Comparing densities and applying \eqref{gibbs} gives
$g\ge\log Z>0$.

Centre this law as in \sect{identities}. The geometry and the profile
calculation above still apply. By convexity of entropy and positivity
of the signed quadratic form,
\[
 \begin{aligned}
 M(\rho')&\ge M(\sigma')+\int(\rho'-\sigma')\log\sigma',\\
 D(\rho')&\ge D(\sigma')+2\int(\rho'-\sigma')U^{\sigma'} .
 \end{aligned}
\]
The added terms are $o(1)$ by \eqref{trialclose}. In particular $M$
diverges and so does $K$ by \eqref{crudeKL}. We may now apply
\eqref{approach}, already proved for arbitrary competitors without
using a trial. It gives $F=\es+o(1)$. Thus the same substitution gives
\begin{equation}\label{trialK}
 K\ge 2\log(1/d)+\kappa-o(1)
\end{equation}
in the centred frame, without refitting the centres of the trial.

\section{A common weight for both bounds}\label{weight}

Work in the balanced frame. Put
\[
 \sigma_+=p_r,\qquad \sigma_-=mp_{-r},\qquad \sigma_r=\sigma_++\sigma_-,\qquad
 W[s_1]=e^{\es}J[\sigma_r;s_1] .
\]
We may replace $a,b$ in the first argument of $J$ by $r,-r$ at
relative cost $1+o(1)$, keeping the second argument fixed. Indeed the
Poisson density ratios are $1+o(1)$. The widths $1-|a|^2$ and
$1-|b|^2$ are each $(1+o(1))(1-r^2)$, since the logarithm of
$1-|z|^2$ has bounded hyperbolic gradient. Thus the boundary distances
have the same relative accuracy, and \eqref{potential} gives the result.
We can likewise replace $\sigma$ by $\sigma_r$ when it occurs as
the second argument.

The proof of Lemma~\ref{cap} gives
\begin{equation}\label{assign}
 W[s_1]\le C_N'\sum_i \sigma_+(z_i)^\gamma s_1(z_i)^{1-\gamma}
  \prod_{j\ne i} \sigma_-(z_j)^\gamma s_1(z_j)^{1-\gamma}.
\end{equation}
Each term assigns one coordinate to the positive pole and the other
$m$ to the negative pole.

\step{An exact factorization}
For \emph{any} distinguished coordinate $x$ and the remaining
coordinates $y=(y_1,\ldots,y_m)$,
\begin{equation}\label{weight-id}
 \begin{aligned}
 W[s_1]={}&\frac{\sigma_+(x)}{N}L_{m,-r}(y)
     \prod_j \left(\frac{(1+r^2)|x-y_j|}
                          {|x+r|\,|y_j-r|}\right)^{2\gamma}\\
 &\times\left(\frac{s_1(x)}{\sigma_+(x)}\right)^{1-\gamma}
     \prod_j\left(\frac{s_1(y_j)}{\sigma_-(y_j)}\right)^{1-\gamma}.
 \end{aligned}
\end{equation}
To check the normalizing constant, use \eqref{chord} to write
\begin{equation}\label{pushed}
 L_{j,c}(y)=\frac{|\Delta(y)|^{2\gamma}}{(2\pi)^j Z_j}
              \prod_i(2\pi p_c(y_i))^{1+\gamma(j-1)}.
\end{equation}
Each coordinate contributes a Jacobian and occurs in $j-1$ pairs.
By \eqref{potential},
$e^{-D(\sigma_r)}=(1-r^2)^{1+m^2}(1+r^2)^{2m}$.
Dividing the defining weight by the displayed factors leaves
\[
 e^{\es}\frac{Z_m}{Z_N}\left(\frac{m^m}{N^N}\right)^{1-\gamma}
 =\frac1N
\]
as the coefficient of $\sigma_+(x)L_{m,-r}(y)$ and the products.
Also $L_{j,c}\le C_N'\prod_i p_c(y_i)$ by transport from zero.
This product domination and the exact coordinate marginals will
be used together.

\step{A core of mass close to one}
On $|x-1|<1$ and $|y_i+1|<1$ for every $i$, use $s_1=\sigma_r$
and retain the subdensity
\begin{equation}\label{core}
 \frac1N \sigma_+(x)L_{m,-r}(y)\prod_j\frac{|x-y_j|^2}{4}.
\end{equation}
Indeed the last two ratios in \eqref{weight-id} are at least one,
$(1+r^2)/(1+r)^2\ge1/2$, $|x-y_j|\le2$ and $\gamma<1$.
Sum over the $N$ disjoint choices for the singleton label.
Under the product law $\sigma_+(x)L_{m,-r}(y)$ each cap exclusion costs
at most $2d$ by the second moment about the pole. Independence of
$x$ and each $y_j$ with means $r,-r$ gives
$\E(1-|x-y_j|^2/4)=(1-r^2)/2\le d$.
The product loss is bounded by the sum of the losses. Thus the
total core mass lies in $[1-(2N+m)d,1]$. Since the symmetrized
product dominates the core, its $L^1$ distance from it is $O(d)$.

\section{Two exceptional counts below one}\label{below}

\step{A common reduction when the limiting inverse temperature is at most one}
Here $d=o(B)$. The moment bound preceding \eqref{mainlaw} gives $D_0\le mH/s_2+C_{s_2}d$
for every fixed $s_2>0$. Letting $s_2$ grow after taking upper
limits gives $D_0=o(B)$. The squared belt mass in \eqref{maincut}
is $O(B^2)$ by $\rho(B_0)\le C(D_0+p)$. Hence $F(Q)\ge\es-o(B)$.

In \eqref{charge} we can use $W[\sigma_r]$ on $E$ to within $o(B)$ in
the upper bound. For fixed $\eta>0$, the projection bound and
$x\log x-x+1$ give $\rho\le(1+\eta)\sigma_r+e_\eta$,
$\int e_\eta=O_\eta(B)$ eventually. The excess above $1+\eta/2$
times either fitted reference is controlled by relative entropy and
$pv$ costs $Np$. In $W[\rho]$ use subadditivity at each coordinate,
\[
 \rho^{1-\gamma}\le (1+\eta)^{1-\gamma}\sigma_r^{1-\gamma}
                       +e_\eta^{1-\gamma}.
\]
The term without excess is at most
$(1+\eta)^{N(1-\gamma)}W[\sigma_r]$. Only for terms with an
$e_\eta$ factor do we now bound the Vandermonde part as in
\eqref{assign}. Some coordinate is on its wrong side. A wrong-side reference factor
integrates to $O(B)$ and an unrestricted excess factor costs
$O_\eta(B^{1-\gamma})$. A wrong-side excess factor alone
costs $O_\eta(d^\gamma B^{1-\gamma})=o(B)$ by H\"older.
Remaining unrestricted factors cost $O(1)$.
Use $\int_E W[\sigma_r]=O(B)$ and then $\eta\downarrow0$.

Conversely, with $s_0=1$, use the summed core \eqref{core} of
$W[\sigma_r]$, of mass between $1-O(d)$ and one, and all weight
on $E$. The negative cap $|z+1|<1$ is disjoint from $I$.
The core differs in mass norm by $O(d)$ from the symmetrized product
$L_{1,r}\otimes L_{m,-r}$ since it is dominated by that product
after symmetrization. Thus normalization gives the stated $O(B)$
intensity error. By \eqref{trialK} and $\log(1+x)=x+O(x^2)$ it suffices to compute
$\int_E W[\sigma_r]$ to $o(B)$ uniformly in the cut.

\step{Both counts, with all label choices}

Now suppose $\beta\to\beta_0<1$. Counts at least three cost $O(B^2)$ by two wrong-side factors.
Write $k=1+j$ and $l=m-j$ for the two counts, $j=-1,1$.
Set $X_r=1-r^2$, $s_r=1+r^2$ and $\tau_r=X_r^2/s_r^2$.
For $x_i$ in $I$, $y_i$ outside, change variables
$x_i=(r+\xi_i)/(1+r\xi_i)$, $y_i=(-r+\eta_i)/(1-r\eta_i)$.
Their contribution, including the choices of labels, is
\begin{equation}\label{sector}
 \tau_r^{\gamma j^2}
 \frac{\binom Nk m^{(l-m)(1-\gamma)} Z_kZ_l}{N Z_m}
 \ \mathbb E_{L_k\otimes L_l}
 \left[
   T_r\prod_{i=1}^k |1+r\xi_i|^{-2\gamma j}
      \prod_{i=1}^l |1-r\eta_i|^{2\gamma j}
 \right],
\end{equation}
where $T_r$ is zero off the prescribed sides, and on them equals
\[
 \left[
 \frac{s_r^{m+j^2}\prod_{i,h}|x_i-y_h|}
      {\prod_i|x_i+r|^m\prod_h|y_h-r|}
 \right]^{2\gamma}
 \prod_i(\sigma_r(x_i)/\sigma_+(x_i))^{1-\gamma}
 \prod_h(\sigma_r(y_h)/\sigma_-(y_h))^{1-\gamma}.
\]
Indeed dividing by the two transported ensembles leaves the power
$X_r^{\gamma(1+m^2-k^2-l^2)}$ multiplied by
$\prod_i |x_i-r|^{2\gamma j}\prod_h |y_h+r|^{-2\gamma j}$
besides the cross factors. The change of variables adds exponent
$2\gamma j(k-l)$, leaving $2\gamma j^2$.
The remaining $T_r$ is bounded on the prescribed sides. For almost
every fixed input $(\xi,\eta)$, all $x_i$ eventually satisfy
$|x_i-1|<3/4$, and all $y_h$ satisfy $|y_h-1|>5/4$.
Thus the indicators are eventually one for every allowed cut.
Since $m+j^2+kl=mk+l$, the remaining factors give $T_r\to1$ there.
Negative powers admit
by a fixed margin and $|1+rz|^2=d^2+r|1+z|^2$ on the circle.
The ensemble densities are uniformly bounded.

Write $M_n(a)=\mathbb E_{L_n}\prod_i|1-z_i|^{2a}$, $M_0=1$.
By dominated convergence the expectation in \eqref{sector} is
$M_k(-\gamma j)M_l(\gamma j)+o(1)$ at the current parameter, uniformly
in the cut.
For the positive power $M_n(\gamma)=Z_{n+1}/Z_n$ by fixing one point and rotating the configuration.
For the negative power rotate by $\pi$ and take $a=b=-\gamma$
in the Morris integral \cite[(1.17)--(1.18)]{FW}. The phase is one.
For positive interaction exponent $2\gamma$ the only singularity
comes from the one-point weight, with $1+a+b=1-2\gamma>0$.
For $n\ge1$ divide by $Z_n$ and telescope to obtain
\[
 M_n(-\gamma)=
 \prod_{i=0}^{n-1}\frac{\Gamma(1+(i-2)\gamma)\Gamma(1+i\gamma)}
                          {\Gamma(1+(i-1)\gamma)^2}
 =\frac{\Gamma(1-2\gamma)\Gamma(1+(n-1)\gamma)}
 {\Gamma(1-\gamma)\Gamma(1+(n-2)\gamma)}.
\]
For $j=-1$ we get $m^{1-\gamma}Z_N M_N(-\gamma)/(N Z_m)=C_0$. For $j=1$ the coefficient is
$m^\gamma Z_2 M_2(-\gamma)/2=C_2$ by reflection.
In particular when $m=1$ the two coefficients agree. Since
$\sqrt{\tau_r}\sim d$, the required mass is
$(C_0+C_2+o(1))d^{2\gamma}$.

The coefficient is bounded away from zero near the limiting
parameter. Since $d=o(d^\beta)$, this proves both required
gap estimates for the regime below one.

\section{Intermediate distances at the transition}\label{near}

Suppose $\beta\to1$, possibly crossing one infinitely often.
The reduction of \sect{below} still applies. Here we compute the
exceptional mass directly, without taking the limit of a divergent
moment.

Choose two angular cutoffs $1\ll L_{\rm in}\ll L_{\rm out}$ and fix $0<\delta<1/4$.
In each term of \eqref{assign} take a coordinate on the wrong side
of its assigned pole. Write $w$ for its angular distance to the opposite
pole. The ranges $w<L_{\rm out}d$ and $w>\delta$ cost $O_{L_{\rm out}}(d^{2\gamma})$
and $O_\delta(d)$ respectively, both $o(B)$. For any other coordinate,
the integral beyond $L_{\rm in}d$ from its assigned pole is $O(1/L_{\rm in}+B)$.
This uses the Poisson tail on its own side, where the intensity ratio
is bounded, and the wrong-side estimate on the other. The first
coordinate costs $O(B)$ in all. Up to $O(B/L_{\rm in})+o_{L_{\rm in},L_{\rm out},\delta}(B)$
we therefore need only the following regions. The constant in $O(B/L_{\rm in})$
is independent of both cutoffs and of $\delta$.

\par\smallskip\noindent(1)\enspace One $x$ with $L_{\rm out}d\le w\le\delta$ about $-1$, all $m$ others
   within $L_{\rm in}d$ of $-1$. There are $N$ such choices.
\par\smallskip\noindent(2)\enspace One $y$ in the analogous range about $+1$, one $x$ within $L_{\rm in}d$
   of $+1$, all remaining $m-1$ within $L_{\rm in}d$ of $-1$.
   There are $Nm$ choices.

For small $d$ the regions and their label choices are disjoint.
The short arcs about opposite poles are disjoint, and
$L_{\rm out}>L_{\rm in}$ singles out the intermediate point. In both cases use \eqref{weight-id} for the
indicated $x$. Every chord ratio is
$1+O((L_{\rm in}+1)/L_{\rm out})+o(1)$ by the triangle inequality, including the
short denominator factor in each affected pair. In (1) the same
$|x+r|$ occurs $m$ times, with $m$ fixed. For points at their assigned poles the
intensity ratios tend uniformly to one. For the moving point
$\sigma_r$ may be replaced by the opposite profile at relative
cost $O(\delta^2)+o(1)$. When integrating the rest we can remove
their $L_{\rm in}d$ restrictions with relative error $O(1/L_{\rm in})$. Indeed, write
$I_-$ for the arc of radius $L_{\rm in}d$ about $-1$. Dividing
$L_{m,-r}\le C'_N\prod p_{-r}$ by the marginal $p_{-r}(z)$ gives,
for almost every $z$,
\[
 \Pr_{L_{m,-r}}\!\big(\exists i\ge2:\ y_i\notin I_-\mid y_1=z\big)
 \le C'_N(m-1)\int_{I_-^c}p_{-r}=O(1/L_{\rm in}).
\]
The bound is uniform in $z$ and vanishes for $m=1$. The single
independent point obeys the same tail estimate about $+1$.
The factors $N$ and $Nm$ thus
leave respectively the integrals of $\sigma_+^\gamma \sigma_-^{1-\gamma}$
about $-1$ and $\sigma_-^\gamma \sigma_+^{1-\gamma}$ about $+1$.

With both angular branches, the first reduced profile integral has integrand
\[
 \frac{2\,m^{1-\gamma}}{\pi\,4^\gamma}
       d\, w^{2\gamma-2}\big(1+O(\delta^2+L_{\rm out}^{-2})+o(1)\big)\dd w
\]
and the second has $m^\gamma$ in place of $m^{1-\gamma}$.
Indeed $p_r$ at the opposite pole is asymptotic to $d/(4\pi)$
and the near kernel is $d/(\pi w^2)$ to this accuracy.
Both prefactors tend to $\sqrt m/\pi$. The same end truncations
in $d\int_d^1 w^{2\gamma-2}\dd w$ cost $o(B)$.
Take the sequence limit first, then $L_{\rm in},L_{\rm out}/L_{\rm in}\to\infty$ and
$\delta\downarrow0$. By \eqref{endpoints} the result is
\[
 \int_E W[\sigma_r]=(2\sqrt m/\pi+o(1))\wint_\beta(d).
\]
The two exceptional regions supply equal halves in the limit.
The core loss $O(d)$ is negligible here, proving the upper and
lower estimates at the transition.

\section{The optimal intensity between the caps}\label{above}

Suppose $\beta\to\beta_0>1$. The loss of order $d$ in the
core can no longer be ignored. We have to charge the mass removed
from the groups as well as optimize what returns in its place.

Now $B\asymp d$. Fix a compact interval $J\subset(1,2)$ containing
$\beta_0$ in its interior. Keep $0<\delta<1/4$ fixed as $d\to0$.
Take disjoint caps $I_\pm=\{|z\mp1|<\delta\}$ and let $G$ be their
complement. The new good event has one point in $I_+$ and $m$ in
$I_-$. Use $E,Q,T,u,v,p$ for this new split. Constants may depend
on $N,J$. Only terms marked $O_\delta$ or $o_\delta$ may also depend
on the aperture.

\subsection*{Cost of cutting off a fitted group}

The new good event is contained in the old one. By \eqref{absorb}
the old bad mass and the old divergence $H$ are $O(d)$. The extra
discarded mass is at most $\int_G\rho$ on the old good event.
By \eqref{trunc} and the Poisson tails, $\int_G\rho\le C_{N,J}d/\delta$,
so $p=O(d/\delta)$.

For either group let $L=L_{j,c}$ be its old fitted reference, with
$(j,c)=(1,a)$ or $(m,b)$. Write $f$ for the old group density
relative to $L$. Restrict the old joint law before projecting onto
the group. This gives a subdensity $t\le f$ of mass $1-\theta$,
where $\theta\le2\int_G\rho$ since the old good probability tends
to one. With $\phi(x)=x\log x-x+1$, convexity between $0$ and $f$
gives, for $f\ge1/2$,
\[
 \phi(t)\le(t/f)\phi(f)+1-t/f\le\phi(f)+2(f-t).
\]
On $f<1/2$ we have $\phi(t)\le1\le\phi(f)/\phi(1/2)$.
Thus $\int\phi(t)\dd L=O(H+\theta)$, and
\[
 (1-\theta)\KL(tL/(1-\theta)\Vert L)
 =\int\phi(t)\dd L-\phi(1-\theta)=O(d/\delta).
\]
The implied constant is uniform in small $\delta$.

The shifted kernel estimate in the proof of \eqref{maincut} on the separated caps
has error $O(d\delta)$. Indeed the fitted intensities restricted
to the corresponding caps have second moments about their poles
$O(d\delta)$ by integration of the Poisson profile. Excess above
$e^2$ times those intensities costs $O(d/\delta)$ in mass by the
new entropy bound. Multiplication by $\delta^2$ bounds its contribution
to the moments by $O(d\delta)$. Thus
$F(Q)\ge\es+F(q_+)+F(q_-)-O(d\delta)$, and \eqref{charge} applies
at each fixed aperture.

For either group write $q$ for its law, $u_j$ for its intensity,
$R_j=jp_c$, $I_j$ for its cap and $h_j=\int_{I_j^c}R_j=O_\delta(d)$.
We claim
\begin{equation}\label{exit}
                      F(q)\ge \gamma h_j-o_\delta(d).
\end{equation}
Let $\lambda$ be the probability under $L$ of any exit from
$I_j$. Then $\lambda=h_j+O_\delta(d^2)$ by product domination
of $L$ and the union bound with the pair correction. Fill the
missing part by taking the probability
$P_*=(1-\lambda)q+\mathbf 1_{\{\text{any exit}\}}L$.
Its intensity is $\mu=(1-\lambda)u_j+V$, where $V=R_j$ outside
and $V\le O_\delta(d)R_j$ inside by the same product bound with
one other point outside. Since the two components are disjoint,
\[
 \mathrm{KL}(P_*\Vert L)=(1-\lambda)\mathrm{KL}(q\Vert L)
                       +(1-\lambda)\log(1-\lambda).
\]
On the intensity side,
\[
 \mathrm{KL}(\mu\Vert R_j)\ge
 (1-\lambda)\mathrm{KL}(u_j\Vert R_j)-h_j-o_\delta(d).
\]
Indeed scaling $u_j$ first adds $(1-\lambda)j\log(1-\lambda)$
to the weighted entropy. The outside density contributes zero.
Inside set $x=(1-\lambda)u_j/R_j$, $y=V/R_j$.
The increase of $x\log x$ upon adding $y$ is at least $y+y\log x$
for $x\ge1/2$, hence at least $y-2y|x-1|$. The integrated
error is $o_\delta(d)$ by Pinsker and the bound on $y$.
On $x<1/2$ the increase is at least $y\log y$, and that set
has $R_j$-mass $O_\delta(d)$ by the entropy bound for $u_j/R_j$
and small $\lambda$. The loss relative to $y$ is therefore
$O_\delta(d^2(1+|\log d|))$ there. Finally
$\int_{I_j} V=j\lambda-h_j$. Thus the change from scaling and
restoring is bounded below by
$-j\lambda+(j\lambda-h_j)-o_\delta(d)$. This argument allows
$u_j$ to vanish on part of the cap.

The potential of $u_j-R_j$ is $o_\delta(1)$ as in \eqref{smallpot},
and $\|\mu-u_j\|_1=O_\delta(d)$. Quadratic expansion therefore
gives $D(\mu-R_j)\ge(1-\lambda)D(u_j-R_j)-o_\delta(d)$.
Send $c$ to zero. Relative entropies are invariant under this common
transport, $D$ is invariant on differences, and the uniform intensity
has zero potential. Thus \eqref{free} gives
\[
 F(q)=\mathrm{KL}(q\Vert L)
 -(1-\gamma)\mathrm{KL}(u_j\Vert R_j)-\gamma D(u_j-R_j).
\]
Use the same identity for $P_*$. Since $\lambda=O_\delta(d)$,
\[
 (1-\lambda)\log(1-\lambda)
 =-\lambda+\tfrac12\lambda^2+O(\lambda^3)=-\lambda+o_\delta(d).
\]
Nonnegativity now yields
\[
 0\le F(P_*)\le(1-\lambda)F(q)-\lambda+(1-\gamma)h_j+o_\delta(d).
\]
As $\lambda=h_j+O_\delta(d^2)$, this proves \eqref{exit}.

Summing $h_j$ over the two groups, counting both when $m=1$, gives
$\int_G\sigma_r+O(d\delta)+o_\delta(d)$. Indeed each fitted reference
has density $O(d)$ on the opposite cap and the fitted profiles are
relatively close to the balanced ones. Also
$\KL(u\Vert\rho)\ge\int_G\rho$ by integrating $u\log(u/\rho)-u+\rho$,
as $u=0$ on $G$. For the other direction $\rho\ge(1-p)u$ gives
$\KL(u\Vert\rho)\le-N\log(1-p)=O_\delta(d)$.
Insert the lower bounds for $F(Q)-\es$ and $\KL(u\Vert\rho)$ in
\eqref{charge} first. Replacing $1-p$ by one in these bounds costs
$O_\delta(d^2)$, since $p=O_\delta(d)$. We obtain
\begin{equation}\label{envelope}
 g\le\int_E W[\rho]-\gamma\int_G\sigma_r-(1-\gamma)\int_G\rho
        +O(d\delta)+o_\delta(d).
\end{equation}
Here the integral of the weight is $O_\delta(d)$ as proved next.

\subsection*{Optimizing over the intensity between the caps}

In \eqref{assign} each coordinate outside its assigned cap
costs $O_\delta(d)$ after integration. Indeed on $G$ this follows
by H\"older and $\int_G\rho=O_\delta(d)$. On the opposite cap,
use $\rho\le C_N'\sigma_r+e_0$, $\int e_0=O(d)$. The cost is at most
\begin{equation}\label{opposite}
 C_{N,J}d(\delta+\delta^{2\gamma-1}+\delta^\gamma).
\end{equation}
The assigned kernel contributes $O(d\delta)$. For the other profile
the wrong-side integral in Lemma~\ref{cap} is bounded by a constant
times $d\int_0^{2\delta} x^{2\gamma-2}\dd x
=d(2\delta)^{2\gamma-1}/(2\gamma-1)$. Here $2\gamma-1$ is bounded
away from zero on $J$. H\"older bounds the excess by
$O((d\delta)^\gamma d^{1-\gamma})$. Thus two or more errors cost
$O_\delta(d^2)$.
With no point in $G$, one error is bounded by \eqref{opposite}. With one
point $z$ in $G$ the leading regions have either all $m$ others
in $I_-$ or one other in $I_+$ and $m-1$ in $I_-$.

On those two regions \eqref{weight-id} gives the sum of integrals
\begin{equation}\label{single}
      \int_G (\sigma_+^\gamma+\sigma_-^\gamma)\rho^{1-\gamma}
                    +o_\delta(d).
\end{equation}
Here are details valid also for the trial below. The other
coordinates at their prescribed poles allow the ratios of chords
in \eqref{weight-id} to tend uniformly to one for $z\in G$. At a negative pole
with $x=z$ the limit of $|x-y|/|x+r|$ is one, and similarly when
$z$ is a $y$ with $x$ at the positive pole. The ratios are bounded
by an aperture-dependent constant over the regions. For a remaining
coordinate with assigned profile $P_0=\sigma_+$ or $\sigma_-$, one may replace
$(\rho/P_0)^{1-\gamma}$ by one there at integrated cost
$o_\delta(1)$ against the normalized assigned profile.
Indeed the error is controlled by a constant times
$(\int_{\rm cap}|\rho-P_0|)^{1-\gamma}$ by H\"older and subadditivity.
This tends to zero by the full intensity estimate and the opposite
tail. Product domination and telescoping make the error uniform
in $z$, even after conditioning one $y$ at $z$ under $L_{m,-r}$,
since dividing by the marginal $p_{-r}(z)$ leaves the same product
bound as in \sect{near}. The remaining points then concentrate
at their respective poles, with the same uniformity. Integrate the
factor at $z$ using H\"older on $G$. Counting $N$ choices for $x=z$
and $Nm$ choices for the pair $(x,y=z)$ gives \eqref{single}.

Put $S=(\sigma_+^\gamma+\sigma_-^\gamma)^{1/\gamma}$. The expression
$S^\gamma q^{1-\gamma}-(1-\gamma)q$ for $q\ge0$ has maximum
$\gamma S$ at $q=S$. Equations \eqref{envelope}--\eqref{single} give
\begin{equation}\label{beltcost}
 g\le\gamma\int_G(S-\sigma_r)
   +O\big(d(\delta+\delta^{2\gamma-1}+\delta^\gamma)\big)
   +o_\delta(d).
\end{equation}

\subsection*{Matching density}

Use the exact balanced profiles for the lower bound. Let
\[
 h_{\rm out}=\int_{I_+^c}\sigma_++\int_{I_-^c}\sigma_-,
 \qquad \alpha_d=\frac{N-\int_G S}{N-h_{\rm out}}=1+O_\delta(d).
\]
Take $s_1=S$ on $G$ and $s_1=\alpha_d\sigma_\pm$ on $I_\pm$.
This gives mass $N$, with $\alpha_d>0$ for small $d$.
On the good event use the core \eqref{core} on these smaller caps,
multiplied by $\alpha_d^{N(1-\gamma)}$. Its mass is at least
\[
 \alpha_d^{N(1-\gamma)}(1-h_{\rm out}-O(d\delta))
 =1-h_{\rm out}+(1-\gamma)\Big(h_{\rm out}-\int_G S\Big)
 -O(d\delta)+o_\delta(d).
\]
The exclusions cost at most $h_{\rm out}$ by a union bound.
On retained configurations the product loss is at most
\[
 \sum_j\left(1-\frac{|x-y_j|^2}{4}\right)
 =\sum_j\frac{|x+y_j|^2}{4}
 \le\tfrac12\sum_j\big(|x-1|^2+|y_j+1|^2\big).
\]
The restricted second moments give $O(d\delta)$ after integration.
Add all the weight on the two regions of \eqref{single} with $s_1$ in
place of $\rho$. This contributes
$\int_G S+o_\delta(d)$ by the proof there. The total mass differs
from one by $O_\delta(d)$, and exceeds it by at least
$\gamma\int_G(S-\sigma_r)-O(d\delta)-o_\delta(d)$.
The core differs from the symmetrized product by $O_\delta(d)$
in mass norm and the extra mass is $O_\delta(d)$. After normalization
this proves \eqref{trialclose} by contraction under each marginal. The gain is positive
for sufficiently small fixed $\delta$ by the limit below.

\subsection*{The integral}

Divide by $d$ and take the limit at fixed aperture. In this limit use $\gamma=\beta_0/2$ in
the integrals below. The two profiles
divided by $d$ tend uniformly there to
$\sigma_{+,0}=1/(\pi|z-1|^2)$ and $\sigma_{-,0}=m/(\pi|z+1|^2)$.
At either endpoint the limiting difference is
$O(1+w^{2\gamma-2})$ at angular distance $w$, by the mean value
theorem applied after factoring out the larger profile. It is
integrable. Let $\delta\downarrow0$. Substitution
$x=\sqrt m\tan(\theta/2)$ on $0<\theta<\pi$ and reflection give
the coefficient of $d$ as
\[
 \frac{\gamma\sqrt m}{\pi}\int_0^\infty
  \left((1+x^{-\alpha})^{2/\alpha}-1-x^{-2}\right)\dd x,
  \qquad \alpha=2\gamma.
\]
With $\nu=2/\alpha$, two integrations by parts give for the integral
\begin{align*}
  2\int_0^\infty x^{-2}\big((1+x^\alpha)^{\nu-1}-1\big)\dd x
  &=2\alpha(\nu-1)\int_0^\infty
     x^{\alpha-2}(1+x^\alpha)^{\nu-2}\dd x\\
  &=2(\nu-1)\mathrm B(1-1/\alpha,1-1/\alpha).
\end{align*}
The boundary terms vanish since $1<\alpha<2$. This gives $C_+$,
strictly positive.

For the upper estimate take a limsup after dividing \eqref{beltcost}
by $d$, then send $\delta$ to zero. The error powers vanish because
$2\gamma-1$ stays positive by a fixed margin. For \eqref{lo}, first
choose $\delta$ so that the error in the limiting integral and the
uniform $O(\delta)$ loss from the core after division by $d$ together
cost less than $\eta C_+(\beta_0)/3$. At this fixed aperture the
remaining $o_\delta(1)$ errors vanish as $d\to0$. Since $Z-1=O_\delta(d)$,
$\log Z=Z-1+O_\delta(d^2)$. The mass bound, $g\ge\log Z$,
\eqref{trialK} and continuity of $C_+$ give the two required
inequalities. Together with
\eqref{returnK} and the previous two regimes this proves
\eqref{up} and \eqref{lo}, subject only to the localization proved
in the appendices.

\section{Limits on uniformity}\label{limits}

There are two different questions about uniformity. One asks for a
single comparison constant for the three uncorrected scales in
\eqref{fixed}. The other asks for a single onset of relative accuracy
for the explicit prediction \eqref{answer}.

For each $N\ge2$, $0<\beta<2$ and real $t$ the set in
\eqref{target} is nonempty. Indeed Theorem~\ref{main} supplies a law
at some sufficiently large $t'\ge t$, and that law also qualifies at
$t$. Since $F\ge0$, it follows that $0<R_{N,\beta}(t)\le\es$.

\step{Approaching the transition}
At fixed $N$ the positive multipliers of $e^{-\beta t/2}$ below
one and $e^{-t/2}$ above one diverge as $\beta\to1$. This follows
from \eqref{ampl} and continuity of the offset. Hence no upper
comparison constant for these outer scales works near one, even with
a separate starting time for each $\beta$. Fixing $\beta=1$
first can lose the factor in \eqref{average}, as on $\beta=1+2/t$.

\step{Increasing the number of particles}
For fixed $0<\beta<2$, Stirling gives
$\kappa=(\gamma-1)\log m+\gamma\log\gamma-\log\Gamma(1+\gamma)
         -\gamma+o(1)$ as $m\to\infty$.
For example the second difference of $m\log m$ is
$1/m+O(m^{-3})$. Below one $C_0+C_2\asymp m^\gamma$ by gamma
ratios. The coefficients of the three original orders therefore
grow as positive multiples of $m^{\gamma^2},m^{1/4},m^{\gamma/2}$
respectively. No common upper comparison constant works over all
$N$ even with separate onsets. Moreover $\es=
\log(Z_N/(NZ_m))+(1-\gamma)(N\log N-m\log m)$ stays bounded
for fixed $\beta$, again by Stirling. Since $R\le\es$,
taking $m$ sufficiently large at each $t$ rules out a uniform
relative equivalent \eqref{answer} over unbounded $N$. Indeed
$D_t\to0$ as $m\to\infty$ even at fixed $t$, and the indicated
coefficients diverge. Thus the prediction can exceed twice the
threshold at that cutoff, while the actual gap cannot.

\step{Approaching the endpoints}
Uniformity of \eqref{answer} over the entire parameter interval
already fails for fixed $N$. Take $\beta=t^{-2}$.
Then the predicted value $\pred_{N,\beta}(t)$ tends to
$m/N+1/2\ge1$, whereas
$\es\to m\log(1+1/m)<1$. These obstructions concern
the specified normalizations. No classification of unrestricted
simultaneous limits in all three variables follows.

At the other endpoint, $\es\to0$ as $\gamma\uparrow1$ since
$Z_n=n!$ when $\gamma=1$. At any proposed common starting time
the bound $R_{N,\beta}(t)\le\es$ therefore rules out a positive common
lower multiple of $e^{-t/2}$ near $\beta=2$. This fixed-cutoff argument
alone says nothing about a starting time that depends on $\beta$ or
about relative accuracy after normalization by \eqref{answer} near two.

\step{Removing centring}
The law $L_{N,a}$ has $F=0$ by invariance. Its intensity is $Np_a$,
so \eqref{potential} gives
$K=-N(1+m\gamma)\log(1-|a|^2)$. Without centring, the supremum
would therefore equal $\es$ at every finite cutoff. This also shows
why the frame used in \eqref{returnK} matters.

\appendix
\section{The uniform stability input}\label{stability}

Here we justify exactly the small-deficit estimate used twice below.
For any fixed $n\ge1$ and compact interval $J\subset(0,1)$ there
exist $c,\epsilon>0$ such that, for $\gamma\in J$ and in any centred
frame,
\begin{equation}\label{stable}
 F<\epsilon\quad\Longrightarrow\quad F\ge c(K+M).
\end{equation}
We give the uniform version of the second proof in \cite[\S S5.5]{S}.
This avoids passing from a collection of pointwise thresholds to an
unjustified common one.

\step{Fixed modes}
Put $\omega=\dd z/(2\pi)$, $m_k=\int z^{-k}\rho(z)\dd z$ for $k\ge1$.
We need $|m_k|^2\le C_k F$ with a constant independent of
$\gamma\in J$. We specify the inputs from the earlier free-energy
proof. At smoothing time $s>0$ write $p_s$ for the Poisson average of
$2\pi\rho/n$ with radius $e^{-s}$. Write $V_s$ for the potential of
$\rho_s=np_s/(2\pi)$, $\delta=1-\gamma$, and put
\[
 \dd\mu_s=\prod_{i=1}^n e^{2\gamma V_s(z_i)}
                 p_s(z_i)^\delta\,\dd L_n,\qquad
 I_s=\int\dd\mu_s,\qquad \mathcal L(s)=\log I_s-\gamma D(\rho_s).
\]
Here $\dd L_n$ is ensemble measure. With this normalization
$D(\rho_s)=\sum_{k\ge1}e^{-2ks}|m_k|^2/k$ and
$-\mathcal L(s)=G(\rho_s)$ in the notation of the supplement.
Thus \cite[Lemma S5.1]{S} gives
$0\le-\mathcal L(s)\le G(\rho)\le F$.

\step{Which tests are allowed}
Write $p_s=|b|^2$ with $b$ the exponential of the positive
Fourier modes of $\log p_s$ plus half its mean. Write $G_s$ for
the symmetric analytic factor in \cite[\S5.4]{M}, so that
$|G_s|^2\dd L_n=\dd\mu_s$. Explicitly, with $w_k=e^{-ks}m_k$,
\[
 G_s=\prod_i\left[
   b(z_i)^\delta\exp\left(\gamma\sum_{k\ge1}w_k z_i^k/k\right)\right],
 \qquad \mathcal E=\sum_i z_i\partial_{z_i}.
\]
Use the defining logarithm of $b$ for the fractional power. Smoothness
and positivity of $p_s$ give absolutely summable coefficients with
finite first moment for $\log b$. Thus $G_s$ admits uniform
approximation by symmetric analytic polynomials with uniform convergence
of their Euler derivatives to $\mathcal E G_s$. The tests themselves
may be uniform limits of analytic polynomials in \emph{all} $n$
variables, with no symmetry requirement.

Put $S_k=\sum_i z_i^k$. For each positive integer $q$,
\cite[(5.5)]{M} gives
\begin{align*}
 T_q&=\int\sum_{k=1}^q\left[
 \gamma(2\Re(S_k u_k)-|u_k|^2)
 +\delta\sum_i(2\Re(z_i^k v_{ik})-|v_{ik}|^2)\right]\dd\mu_s\\
 &\le U_s:=\Re\langle G_s,\mathcal E G_s\rangle_{L^2(L_n)}.
\end{align*}
Start with the tests of \cite[\S5.4]{M}. Changing only mode one
adds the same integrated gain $\Delta_1$ for every $q$. Hence
$\Delta_1\le U_s-T_q$. By the scalar tail identity and cancellation
in that section, using \cite[(5.6)--(5.7)]{M},
\[
 \Delta_1\le\lim_{q\to\infty}(U_s-T_q)=\tfrac12 I_s\mathcal L'(s).
\]
The original first tests are $u_1=e^{-s}m_1=0$ by centring and
$v_{i1}=v(z_i)$ with $zv(z)=1-b(0)/b(z)$.
The singularity at zero is removable. The Fourier construction
gives uniform analytic approximation of $v$ and thus of the
sums used below.

Put $B_1=\sum_i v(z_i)$. Replace $u_1$ by $\delta B_1/(n+1)$ and
$v_{i1}$ by $v(z_i)-\gamma B_1/(n+1)$. Linear terms involving $S_1$
cancel. The new tests remain analytic and the pointwise gain is
\[
 \frac{\gamma\delta}{(n+1)^2}
       \bigl(2(n+1)-\delta-n\gamma\bigr)|B_1|^2 .
\]
The coefficient has a positive lower bound on $J$. On $1\le s\le2$
the Poisson kernel is bounded above and below by positive constants,
and $V_s$ is uniformly bounded by absolute convergence of its Fourier
series. Thus $\int|B_1|^2\dd L_n\le C\mathcal L'(s)$.

To control a single $v$, replace $z_i$ by an extra variable $y$ in
$B_1$, calling the result $B_{1,i}$. Then
$nv(y)=\sum_i B_{1,i}-(n-1)B_1$.
Square and integrate in the $n+1$ variables against $\omega^{n+1}$
times the minimum of the $n+1$ ensemble densities relative to
$\omega^n$ obtained by dropping one variable. Its integral in the
$z_i$ is independent of $y$ by rotation, positive off the collision
diagonals in the integrand, and continuous in $\gamma$ by bounded
convergence. Hence it is bounded below uniformly on $J$.
Each square on the right is controlled by the ensemble square.
It follows that $\int |v|^2\dd\omega\le C\mathcal L'(s)$.
Finally for every $k\ge1$,
\[
 e^{-ks}|m_k|/n
 =\left|\int z^k p_s\dd\omega\right|
 =\left|\int z^k\overline{zv}\,p_s\dd\omega\right|
 \le \|p_s\|_\infty\|v\|_{L^2(\omega)} ,
\]
since $z^k b(z)$ has zero mean. Integrating the squared estimate
from 1 to 2 proves the fixed-mode bound.

\step{Products and entropy}
If \eqref{stable} fails, pass to a sequence with $\gamma$ convergent
in $J$, $F\to0$, $T=K+M>0$ and $F/T\to0$. Set $a=n/(2\pi)$ and
$\lambda=(\rho-a)\dd z$. Both $\lambda$ and $\lambda/\sqrt T$
converge weakly to zero by the mode bounds and trigonometric
approximation. Their total variations are bounded by $2n$ and
$\sqrt{2n}$ respectively by mass and Pinsker.

Write $1+E=\int\prod_i(\rho(z_i)/a)\dd L_n$. Expanding the product,
the constant term is one and the linear terms vanish by the uniform
marginals. Divide each remaining term by $T$ by scaling two of its
$\lambda$ factors by $1/\sqrt T$. The ensemble density converges
uniformly as $\gamma$ tends to an interior limit, including on the
diagonals. Approximate its limit by finite sums of product functions
and use the variation bounds to get $E/T\to0$. For $n=1$ there are
no remaining terms. The product tilt is positive $P$-almost surely
since the intensity is a sum of nonnegative marginals. Comparing
$P$ to that normalized tilt gives
$M-K\le\log(1+E)\le E$.

\step{A singular kernel in the same argument}
We claim $D(\rho)/T\to0$. The zero angular mean of the kernel allows
us to put $\lambda$ in both slots. For $h=|z-w|$ the continuous part
$-\log\max(h,r)$ gives the desired limit for fixed $0<r<1$.
To handle $\Lambda=\log_+(r/h)$ set
$\phi(u)=u\log(u/a)-u+a$ and $b_r=\sup_z\int_{|z-w|<r}\rho(w)\dd w$.
For $u=\rho(z)$ and $v=\rho(w)$ on $h<r$ we have
\[
 |u-a|\,|v-a|\Lambda
 \le 2u\phi(v)+2v\phi(u)
       +16a(\phi(u)+\phi(v))\sqrt{r/h}.
\]
For $u,v\le4a$ this follows from $(u-a)^2\le10a\phi(u)$
and $\Lambda\le2\sqrt{r/h}$. If $u>4a$ use $u\le4\phi(u)$ and
$v\Lambda\le2\phi(v)+2a e^{\Lambda/2}$ in $u(v+a)\Lambda$.
Exchange the two variables for the remaining case.
As $\int\phi(\rho)=M$, integration bounds the error by
$M(4b_r+C\sqrt r)$ since $|1-z|^{-1/2}$ is integrable on the circle.
Weak convergence of the intensities to constant density gives
$\lim_{r\downarrow0}\limsup b_r=0$ by a finite covering with arcs.
Using $M\le T$ proves the claim.

Now divide
$\gamma T=2F+2\gamma D(\rho)+(2-\gamma)(M-K)$ by $T$.
The right hand side has nonpositive limsup, contradicting
$\inf J>0$. This proves \eqref{stable}.

\section{Localization at high entropy}\label{cutappendix}

We prove Proposition~\ref{loc}. We include the cut argument to
separate the inputs from any assertion about the critical sublevel.
The estimates adapt the conditioning and cut lemmas of
\cite[\S S5.6]{S}. All constants can be taken uniform on the compact
parameter intervals in the proof.

\step{Why a singleton}
Write
\[
 \alpha(x)=\log\Gamma(1+\gamma x)-x\log\Gamma(1+\gamma)
             +(1-\gamma)x\log x-\log\Gamma(1+x)
\]
for $x>0$, with $\alpha(0)=0$. We have $\alpha(1)=0$ and
$\eps_k=\alpha(N)-\alpha(k)-\alpha(N-k)$.
For $p(x)=x^2(\log\Gamma)''(1+x)$ the trigamma integral and two
integrations by parts with $w(t)=t/(e^t-1)$ give
\[
 p(x)=x-\tfrac12+\int_0^\infty e^{-xt}w''(t)\dd t .
\]
Here $w(0)=1$, $w'(0)=-1/2$, and $w''>0$ since
$w(t)=y\coth y-y$ with $y=t/2$ and
$(y\coth y)''=2(y\coth y-1)/\sinh^2y>0$ in $y$.
Thus $p'(x)<1$, which gives
\[
 x^2\alpha''(x)=p(\gamma x)+(1-\gamma)x-p(x)>0.
\]
Strict convexity gives $\es>0$ and the minimum asserted before
\eqref{split}. For fixed $N$ any other cost stays separated from
$\es$ as $\gamma$ tends to an interior value.

\step{A crowded arc}
Use the symmetrized law in its centred frame. By \eqref{crudeKL},
$K\le D(\rho)+F/\gamma+O(1)$. If each arc of angular half-length
$r\le1$ carries mass at most $3/4$, then
\[
 D(\rho)\le \tfrac{15}{16}M+O(1+|\log r|).
\]
Indeed at angular distance $v$ the kernel is bounded by
$\log(\pi/(2r))+\log_+(r/v)$.
On $v<r$ use
$\rho(y)\log(r/v)\le(5/4)(\rho(y)\log_+\rho(y)+(r/v)^{4/5})$.
Integrate against $\rho(x)$, using the mass bound for the first term
and $\int_{v<r}(r/v)^{4/5}\dd y=10r$ for the second.
Also $\int\rho\log_+\rho\le M+O(1)$.
Take $r=e^{-\sqrt K}<2/3$ for large $K$. These bounds and \eqref{crudeKL} would give
$K=O(1+\sqrt K)$, impossible. Hence there is such an arc of mass
at least $3/4$.

\step{An almost deterministic count}
Take chordal distance $s(z)$ from its midpoint, and consider radii
from $r$ to $2/3$. Divide this interval of logarithmic length $L$
into $\lfloor\sqrt L\rfloor$ equal logarithmic parts.
One annulus $(r_1,r_2)$ has intensity mass $\theta_0=o(1)$ and
$\lambda=\log(r_2/r_1)\to\infty$. For every $t$ in this interval
put $I_t=\{s<t\}$ and let $J_t$ be the number of particles there.
We show that $\Var J_t=o(1)$ uniformly.

Let $\varphi$ be one up to $r_1$, zero from $r_2$ and linear in
$\log s$ between. For every difference $f$ of equal-mass profiles,
\[
 \left|\int\varphi f\right|^2\le
   4\sum_{k\ge1} k|\widehat\varphi(k)|^2\,D(f)
 \le D(f)/\lambda ,
\]
where $\widehat\varphi$ uses normalized arc measure. The first
inequality follows by Cauchy--Schwarz and the Fourier energy formula.
For the second, $4\pi\sum_{k\ge1}k|\widehat\varphi(k)|^2$ is the
Dirichlet integral of the harmonic extension. Extending the cutoff
using Euclidean distance to the same boundary point in the disk
costs at most $\pi/\lambda$, since at each radius the disk occupies
at most a half-circle. Apply the Dirichlet principle.

Write $\theta_j$ for the count probabilities and $\rho_j$ for the
conditional intensities, omitting zero probabilities. Expansion as
in \eqref{mix} for all counts gives
$\gamma\sum\theta_jD(\rho_j-\rho)\le F+\log(N+1)$.
The difference between $j-\E J_t$ and
$\int\varphi(\rho_j-\rho)$ is at most the sum of the two annulus
masses, bounded by $2N$ and averaging to $2\theta_0$. Thus
\[
 \Var J_t\le\frac{2(F+\log(N+1))}{\gamma\lambda}+8N\theta_0 .
\]
For two independent copies the probability they differ is at most
twice this variance and at least one minus the largest count probability.
The mean lies in $[3/4,9N/16]$. Indeed, projection on the midpoint
direction is at least $7/9$ inside and at least $-1$ outside, so use
centring. The dominant count is therefore interior.

\step{A cut that keeps cross dependence under control}
For $s(x)<s(y)$ put $u=s(x)/s(y)$ and $w(x,y)=-\log(1-u)$.
Averaging over cuts with measure $\dd t/(\lambda t)$ shows that
for some $t$,
\[
 \iint_{I_t\times I_t^c}w(x,y)\rho(x)\rho(y)\dd x\dd y
 \le N^2/\lambda .
\]
Indeed separation has probability at most $\log(1/u)/\lambda$,
and $-\log(1-u)\log(1/u)\le1$ by bounding the two factors by
$u/(1-u)$ and $(1-u)/u$.

For this cut pass to a subsequence with fixed dominant count $k$,
of probability $\theta\to1$. In \eqref{split} condition on this
count. The ordered joint law is $q$, and write $\E_0$ for expectation
under the product of its two group marginals. Subtract
$-k\sum_j\log s(y_j)$ from $C$, leaving
$C'=-\sum_{i,j}\log(|x_i-y_j|/s(y_j))$. The subtracted bounded
function has the same mean under the two laws. The ratios lie between
$1-u$ and $1+u$ for the respective pairs. Thus
$|C'|\le W_0=\sum_{i,j} w(x_i,y_j)$ and $-C'\le N^2\log 2$.
The conditional intensity is at most $\rho/\theta$, giving
$\E_0 W_0\le N^2/(\lambda\theta^2)$.
By Gibbs' inequality
\[
 \KL(q\Vert q'\otimes q'')+2\gamma\E_q C'
 \ge -\log\E_0 e^{-2\gamma C'}\ge -C_N'\E_0 W_0,
\]
since $e^x\le 1+C_N'x_+$ for $x\le2N^2\log2$, by the mean value
theorem. Apply this with $x=-2\gamma C'$ and use $\log(1+u)\le u$
for $u\ge0$.
The remaining term $-2\gamma\E_0 C'$ has the same lower bound
up to a constant. Equation \eqref{mix} and \eqref{split} now give
\[
 \es>F(P)\ge
 \theta\left(\eps_k+F(q')+F(q'')-\frac{C_N'}{\lambda\theta^2}\right)
 -h(1-\theta).
\]
The case $\theta=1$ uses \eqref{split} directly. By strict ordering
and nonnegativity we must have $k=1$ or $m$, with both group deficits
tending to zero.

\step{Balancing the centres}
Name a singleton first, even if it was the outside group. After
centring each group, apply \eqref{stable} and Pinsker, then project
and undo the centring. Their intensities are $o(1)$ in $L^1$ from
$p_{a_0},mp_{b_0}$ for some $a_0,b_0\in\D$. The normalized group
intensities live on disjoint sets. Thus $\|p_{a_0}-p_{b_0}\|_1\to2$.
Their hyperbolic distance must diverge. Indeed, send the first centre
to zero. Any second centre in a compact subdisk would give a uniform
positive lower bound for the overlap.

By moving the hyperbolic midpoint to zero and rotating, we send
$a_0,b_0$ to $r,-r$, where $r=1-d\uparrow1$. Work in this frame.
The deficit and the $L^1$ errors are unchanged. For every cut of
the form used in Lemma~\ref{cap}, the probability of count one tends uniformly to one.
On the original dominant event this follows by bounding the probability
of a misplaced particle by the expected number misplaced, which tends
to zero by the Poisson tails. Its complement has probability $1-\theta$.
Also $\|\rho-p_r-mp_{-r}\|_1=o(1)$ since that complement has
intensity mass $N(1-\theta)$ before normalization.

\step{Second cut}
Let $B_0=\{1/2\le |x-1|\le3/2\}$. Then $\rho(B_0)=o(1)$, where
$\rho(B_0)=\int_{B_0}\rho$. For each law choose $s_0$ in the range of Lemma~\ref{cap} so that
\begin{equation}\label{cut}
 \iint_{(I\times I^c)\cap B_0^2}\log_+(1/|x-y|)
       \rho(x)\rho(y)\dd x\dd y\le C\rho(B_0)^2.
\end{equation}
Indeed, under a uniform cut in $[3/4,5/4]$ the probability of separating
$x,y$ is at most $2|x-y|$ by the reverse triangle inequality.
Multiplication by the logarithm leaves a bounded function.

Write $p=P(E)=o(1)$ for the wrong-count probability and use
\eqref{mix} with $Q$ the count-one law. Here and below $q_+,q_-$
refer to its ordered group marginals of sizes $1,m$ respectively.
Their intensities $u_+,u_-$ are the restrictions of $u$ to the two
sides. They are within $o(1)$ in $L^1$ of $p_r,mp_{-r}$, respectively,
since $\|\rho-u\|_1\le2Np$ and the Poisson tails are $O(d)$.
The signs continue to distinguish the groups when $N=2$.

Shift the cross kernel in \eqref{split} to $-\log(|x-y|/2)$.
Both expectations gain $m\log2$, so we can drop the now nonnegative
correlated term and the mutual information for a lower bound.
Separated pairs closer than $1/4$ have both endpoints in $B_0$.
For these pairs use \eqref{cut} and $u\le\rho/(1-p)$. Otherwise
$|x+y|^2/4=1-|x-y|^2/4\le63/64$, so
\[
 -\log(|x-y|/2)=-\tfrac12\log(1-|x+y|^2/4)
       \le C|x+y|^2\le 2C(|x-1|^2+|y+1|^2).
\]
Consequently we have \eqref{maincut}, with error $o(1)$ by the intensity bounds.
Since $F(P)<\es$, \eqref{mix} forces $F(q_\pm)\to0$. After centring
each of the two new groups, apply \eqref{stable} again. Undoing the
two maps gives the fitted centres in \eqref{fit}. By random-coordinate
projection and Pinsker, $p_a,p_b$ differ by $o(1)$ in $L^1$ from
$p_r,p_{-r}$, respectively. Send each old centre to zero.
The first moment of the new profile in this frame tends to zero,
and that moment is its disk parameter. This proves that both
hyperbolic displacements tend to zero and finishes the proof of
Proposition~\ref{loc} and hence Theorem~\ref{main}.

\clearpage
\section*{Provenance and verification}
This article develops the rate question following the threshold result
of \cite{S}. It combines and revises two private notes by the author,
one on the order of the gap and one on its leading term. The proof
uses the free-energy and variational estimates cited from \cite{M,S}.
The diagram was drawn for this article from its proof dependencies.

The \href{https://github.com/mk1over137-source/atemporal-math/tree/log-gas-gap-v1.0.0}{Lean 4.37.1 sources} and
\href{https://github.com/mk1over137-source/atemporal-math/blob/9f3058d4feb1e5a1d1449f37e83ff255a3feabe1/Challenge.lean}{formal statements} are preserved in the versioned archive at
\href{https://doi.org/10.5281/zenodo.25901183}{\mbox{Zenodo 10.5281/zenodo.25901183}}.
The \href{https://github.com/mk1over137-source/atemporal-math/actions/runs/53313950944}{verification run} checked all seven targets
at commit \texttt{9f3058d4}.

The Lean theorem \texttt{leading\_term} in
\texttt{Thermal.Stability.Rate.Leading} proves
the compact uniform law, the fixed-parameter equivalent and the moving
limit of Theorem~\ref{main}. The uniform clause includes eventual
nonemptiness and boundedness above. The formal construction also
uses escape from the earlier private order proof. Here we derive
\eqref{approach} directly. The fixed critical scale in Lean uses $(1+t)e^{-t/2}$
in place of $t e^{-t/2}$. The formal proof uses a marginal entropy budget,
a sufficient pair of one-sided entropy bounds in place of the full
calculation \eqref{returnK}, and a trial with a separately charged
mass surplus above one.
The two arguments establish the same equivalent. The formal statement
does not identify the trial laws or certify every intermediate
estimate in this exposition.

The additional formal result \texttt{no\_common\_upper} fixes a
single arbitrarily late cutoff and then varies $\beta$ in a punctured
neighbourhood of one. In \sect{limits} we use the fixed-parameter
coefficients to rule out a common upper constant even with separate
starting times. The example without centring is a direct calculation
in the paper.

\smallskip
\noindent\emph{Citation convention.} Theorem and equation numbers
in citations refer to the linked preprint versions.

\Needspace{12\baselineskip}
\section*{AI use declaration}
Under Mohan Kolli's direction, OpenAI Codex developed the argument,
drafted the article and prepared this revision. Its contributions include
the width transfer
(\sect{transfer}), the entropy and centring estimates
(\S\S\ref{budget}--\ref{return}), the exceptional integrals and matching
trials (\S\S\ref{weight}--\ref{above}), and the uniform estimates in the
appendices. Codex also prepared the proof diagram, ran numerical checks
and developed and checked the Lean proofs for this extension.
The earlier works \cite{M,S} describe the roles of Anthropic Claude
and OpenAI Codex in their results and formal proofs.
No independent specialist review of this
extension is claimed.


\begin{thebibliography}{99}
\setlength{\itemsep}{3pt}
\bibitem{Carlen} E.~A. Carlen,
\emph{Stability for the logarithmic Hardy--Littlewood--Sobolev inequality
with application to the Keller--Segel equation},
J. Funct. Anal. \textbf{288} (2025), no.~6, article 110818.
\href{https://doi.org/10.1016/j.jfa.2024.110818}{doi:10.1016/j.jfa.2024.110818}.
\href{https://arxiv.org/abs/2312.00614v3}{arXiv:2312.00614v3}.
\bibitem{CC} T.~Carvalho Corso,
\emph{Strictly correlated electrons in a quantum ring: from Kohn--Sham
to Kantorovich potentials}, preprint (2026).
\href{https://arxiv.org/abs/2604.09908v1}{arXiv:2604.09908v1}.
\bibitem{CMNN} R.~Chhaibi, P.-L.~M\'eliot, J.~Najnudel and A.~Nikeghbali,
\emph{Fisher--Hartwig asymptotics and critical moments for the circular
beta ensemble}, preprint (2026).
\href{https://arxiv.org/abs/2611.02205v1}{arXiv:2611.02205v1}.
\bibitem{FK} P.~J. Forrester and J.~P. Keating,
\emph{Singularity dominated strong fluctuations for some random matrix averages},
Comm. Math. Phys. \textbf{250} (2004), no.~1, 119--131.
\href{https://doi.org/10.1007/s00220-004-1121-8}{doi:10.1007/s00220-004-1121-8}.
\mbox{\href{https://arxiv.org/abs/math-ph/0402001v1}{arXiv:math-ph/0402001v1}}.
\bibitem{FW} P.~J. Forrester and S.~O. Warnaar,
\emph{The importance of the Selberg integral},
Bull. Amer. Math. Soc. (N.S.) \textbf{45} (2008), no.~4, 489--534.
\href{https://doi.org/10.1090/S0273-0979-08-01221-4}{doi:10.1090/S0273-0979-08-01221-4}.
\href{https://arxiv.org/abs/0710.3981v1}{arXiv:0710.3981v1}.
\bibitem{M} M.~Kolli, \emph{Sharp Lieb--Oxford and free-energy bounds for
the one-dimensional log gas}, preprint (2026).
\href{https://hexagonmath.org/2612.09804v1}{Hexagon 2612.09804v1}.
\bibitem{S} M.~Kolli, \emph{Independent weights and related estimates for
the one-dimensional log gas}, supplement (2026).
\href{https://hexagonmath.org/2612.09489v1}{Hexagon 2612.09489v1}.
\end{thebibliography}
\end{document}